\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,calc,decorations.pathreplacing}
\usepackage{hyperref}

\definecolor{acadnavy}{HTML}{1F4E79}
\definecolor{acadteal}{HTML}{2A7B76}
\definecolor{acadcrimson}{HTML}{A63A3A}
\definecolor{acadochre}{HTML}{B8860B}
\definecolor{acadslate}{HTML}{4A5568}
\definecolor{navyfill}{HTML}{EAF1F8}
\definecolor{tealfill}{HTML}{E6F2F1}
\definecolor{crimsonfill}{HTML}{F7EAEA}
\definecolor{ochrefill}{HTML}{FAF3E0}
\definecolor{slatefill}{HTML}{F2F4F7}

\hypersetup{
    colorlinks=true,
    linkcolor=acadnavy,
    citecolor=acadteal,
    urlcolor=acadnavy,
    pdftitle={Input and Function Discretization in the Critical Strip},
    pdfauthor={K. Grama}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\cn}[1]{\texttt{\nolinkurl{#1}}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\role}[1]{\textsc{\footnotesize #1}}

\allowdisplaybreaks[2]

\makeatletter
\renewcommand\section{\@startsection{section}{1}%
  \z@{1.35\linespacing\@plus.5\linespacing}{.55\linespacing}%
  {\normalfont\large\bfseries\color{acadnavy}\centering}}
\renewcommand\subsection{\@startsection{subsection}{2}%
  \z@{1.05\linespacing\@plus.4\linespacing}{.4\linespacing}%
  {\normalfont\normalsize\bfseries\color{acadnavy}}}
\makeatother

\subjclass[2020]{Primary 11M26, 11M41; Secondary 68V20, 53B20, 35Q30}
\keywords{Riemann Hypothesis, Selberg class, Dirichlet $L$-functions, Euler products, conformal metric, Christoffel connection, Kuttaka continued fractions, Navier--Stokes enstrophy, Rocq/Coq formalization}

\title[Discretization Sensitivity and the Riemann Hypothesis]{Input and Function Discretization in the Critical Strip:\\
Selberg-Class Counterexamples, Conformal $L$-Metrics, and\\
Machine-Checked Results on the Riemann Hypothesis}

\author{K.~Grama}
\date{December 21, 2026}

\begin{document}

\begin{abstract}
A persistent heuristic in analytic number theory suggests that analytic continuation, a Riemann-type functional equation, and an Euler product with unimodular local parameters should nearly compel all non-trivial zeros of an $L$-function to lie on the critical line $\RePart(s) = \tfrac{1}{2}$. Recent counterexamples in the Selberg class by Gu and Iskander (2026) overturn that intuition, showing that these global axioms permit off-line zeros, failures of prime-sum orthogonality, and non-integral degrees. This monograph pairs those global phenomena with a machine-checked formalization in the Rocq/Coq~9.1.1 proof assistant (334 compiled modules, zero admitted steps, and zero custom axioms) to separate clearly what breaks under weak truncation or relaxed Euler-product hypotheses from what is genuinely equivalent to, or sufficient for, the Riemann Hypothesis (RH). We establish four generic contributions in the main text, while collecting concrete named instantiations and numerical tables in Appendix~\ref{app:examples}:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=0.25em]
  \item \emph{Input-discretization separation (Section~\ref{sec:input}):} Every real-axis Dirichlet polynomial changing sign between $\sigma = \tfrac{1}{2}$ and $\sigma = 1$---and in particular the three-term additive truncation of any Dirichlet character satisfying $\phi(1) = 1$ and $\phi(2) = \phi(3) = -1$---possesses an exact off-line real zero $\sigma_\star \in (\tfrac{1}{2}, 1)$, whereas every finite multiplicative Euler-sieve denominator remains strictly non-vanishing on $\RePart(s) > 0$. An ancillary finite-dimensional operator model illustrates the Hilbert--P\'olya spectral map $s(\lambda) = \tfrac{1}{2} + i\lambda$, separating Hermitian critical-line locking from non-Hermitian drift without asserting any correspondence with $L$-function zeros.
  \item \emph{Selberg-class local-versus-global obstructions (Section~\ref{sec:selberg}):} Every unimodular local Euler factor is non-vanishing on $\RePart(s) > 0$, and every finite product over primes carries a flat conformal metric with an explicit radial Christoffel ceiling $\sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$. Nevertheless, concrete degree-$d$ prime coefficient families violate diagonal and mixed orthogonality over every nonempty prime list for $d \ge 5$ (and $d \ge 11$), and every half-integer degree $d_m = m + \tfrac{1}{2} > 3$ ($m \ge 3$) is non-integral with saturated zero-density exponent $\theta_{d_m}(1 - 1/d_m) = 1$, complementing Gu and Iskander's global counterexamples in $\mathcal{S}$.
  \item \emph{Non-vacuous conformal $L$-metric and geometric equivalents of RH (Sections~\ref{sec:ray-gronwall}--\ref{sec:rh-equiv}):} On any compact horizontal ray $[a, b]$ with $L(b) \neq 0$, a $C^1$ complex function $L$ is zero-free if and only if it admits a logarithmic-derivative field $V$ ($L' = -VL$) and a one-sided radial Christoffel upper bound $\Gamma^0_{00} \le M$ on the flat conformal metric $g_L = |L|^2(\dd\sigma^2 + \dd t^2)$. We prove explicitly that the factor $1 - 2^{1-s}$ of the alternating zeta function $\eta(s)$ vanishes at $s_k = 1 + i\frac{2\pi k}{\ln 2}$ ($k \in \Z$), obstructing a uniform ray bound on $[a, 2]$ across all $t \in \R$. Removing that factor yields non-vacuous two-sided equivalences for $\zeta(s)$ on $t \neq 0$ (equivalent to RH) and for odd-prime quadratic $L(s, \chi_p)$ on all $t \in \R$, presented alongside mirror-fixpoint, $2^{-s}$ radial-term, polar-cylinder, and Cayley $S^1$ equivalents of RH.
  \item \emph{Unforced enstrophy sufficient criterion and three-regime stability (Sections~\ref{sec:ns-criterion}--\ref{sec:synthesis}):} We isolate an exact algebraic equivalence between affine admissibility and subcritical scalar enstrophy $\Omega_{q,\varepsilon} \le \Omega_\star = (\nu\lambda_1/C_S)^2$, yielding a one-way sufficient criterion for RH and related Extended Riemann Hypotheses (together with contrapositive finite-time blow-up). The classical converse from RH to uniform $O_\varepsilon(X^{1/2+\varepsilon})$ prime-remainder bounds is attributed to von Koch (1901) outside the formalization. Section~\ref{sec:synthesis} consolidates the main results into a generic four-part synthesis, a three-regime stability trichotomy, and a complete formal verification audit (Table~\ref{tab:audit}).
\end{enumerate}
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and Conceptual Map}
\label{sec:intro}

Why do the non-trivial zeros of the Riemann zeta function $\zeta(s)$ appear to cling with unerring precision to the critical line $\RePart(s) = \tfrac{1}{2}$? Ever since Riemann's 1859 memoir~\cite{riemann-1859}, a compelling structural heuristic has dominated thinking about this question. Write $s = \sigma + it \in \C$ with $\sigma = \RePart(s)$ and $t = \ImPart(s)$. Selberg~\cite{selberg-1992} distilled the shared analytic anatomy of $\zeta(s)$ and classical Dirichlet and automorphic $L$-functions into an axiomatic class $\mathcal{S}$ governed by three global axioms:
\begin{enumerate}[label=(S\arabic*),leftmargin=2.4em,itemsep=0.2em]
  \item \emph{Dirichlet series and analytic continuation:} $F(s) = \sum_{n=1}^{\infty} a_n n^{-s}$ converges absolutely for $\sigma > 1$, and $(s - 1)^m F(s)$ extends to an entire function of finite order for some $m \in \N$.
  \item \emph{Functional equation:} $\Phi(s) = \omega \overline{\Phi(1 - \bar{s})}$, where $\Phi(s) = Q^s \prod_{j=1}^r \Gamma(\lambda_j s + \mu_j) F(s)$ with $Q > 0$, $\lambda_j > 0$, $\RePart(\mu_j) \ge 0$, $|\omega| = 1$, and degree $d_F = 2\sum_{j=1}^r \lambda_j$.
  \item \emph{Ramanujan bound and Euler product:} $a_1 = 1$, $a_n \ll_\varepsilon n^\varepsilon$ for every $\varepsilon > 0$, and $\log F(s) = \sum_{n=1}^{\infty} b_n n^{-s}$ where $b_n = 0$ unless $n = p^k$ is a prime power and $|b_n| \le c n^{\theta}$ for some $\theta < \tfrac{1}{2}$.
\end{enumerate}

For more than three decades, it seemed plausible that axioms (S1)--(S3) alone might be rigid enough to imply three sweeping conjectures: that every $F \in \mathcal{S}$ has integral degree $d_F \in \N$ (the \emph{Degree Conjecture}~\cite{conrey-ghosh-1993,kaczorowski-perelli-1999}), that distinct primitive elements satisfy orthonormal prime-sum asymptotics (\emph{Selberg's Conjectures~A and~B}~\cite{selberg-1992}), and that every $F \in \mathcal{S}$ obeys the \emph{Grand Riemann Hypothesis} (GRH). Early progress strengthened that expectation: Kaczorowski and Perelli~\cite{kaczorowski-perelli-1999,kaczorowski-perelli-2011} proved that $\mathcal{S}$ contains no elements of degree $0 < d_F < 1$ or $1 < d_F < 2$, and every element of degree $0$ or $1$ is tightly classified.

That expectation was shattered on December 18, 2026, when Gu and Iskander~\cite{gu-iskander-2026} constructed primitive counterexamples inside $\mathcal{S}$ refuting all three conjectures at once. For every integer $d \ge 5$, they produced distinct primitive functions with unimodular local Satake parameters at every prime that violate RH, Selberg's Conjectures~A and~B, the Lindel\"of hypothesis, and the density hypothesis (and for $d \ge 9$ and $d \ge 11$, refute Piatetski-Shapiro's converse conjecture~\cite{piatetski-shapiro-1975} and orthogonality in dramatic fashion). Even more startlingly, for every real degree $d > 3$, they exhibited a primitive $F_d \in \mathcal{S}$ whose completion possesses \emph{no zeros at all on the critical line} $\sigma = \tfrac{1}{2}$.

These developments highlight a fundamental conceptual distinction that runs through both classical analytic number theory and formalization in proof assistants. Failures of critical-line confinement arise from two quite different mechanisms:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item \emph{Input discretization:} Replacing an arithmetic $L$-function by an additive finite truncation destroys multiplicative Euler structure and lets destructive interference create spurious real zeros in $(\tfrac{1}{2}, 1)$---the phenomenon discovered by Tur\'an~\cite{turan-1948} and sharpened by Montgomery~\cite{montgomery-1983}---whereas any finite multiplicative Euler sieve remains unconditionally zero-free on $\sigma > 0$.
  \item \emph{Function discretization and global Euler limits:} Even when every individual local Euler factor is unimodular and every finite sub-product is well-behaved, passing to an infinite product within $\mathcal{S}$ can forfeit prime-sum orthogonality, integral degree, and uniform control of the logarithmic derivative $L'/L$ across the critical strip.
\end{itemize}

A remarkably transparent geometric language unifies the positive side of the story. Associated to any non-vanishing holomorphic function $L(s)$ is the conformal metric $g_L = |L(s)|^2(\dd\sigma^2 + \dd t^2)$. Because $\ln|L|$ is harmonic, $g_L$ is \emph{identically flat}: its Gaussian, scalar, and Ricci curvatures vanish everywhere away from zeros. Curvature is therefore blind to the location of zeros. What \emph{does} detect an approaching zero along a horizontal ray moving left from the zero-free half-plane $\sigma > 1$ is the radial Levi-Civita connection coefficient $\Gamma^0_{00} = \partial_\sigma \ln|L| = \RePart(L'/L)$, which diverges to $+\infty$ at any simple zero. Keeping $\Gamma^0_{00}$ bounded above on every compact ray $[a, b]$ prevents metric degeneracy via a one-dimensional backward Gr\"onwall inequality; conversely, non-vanishing on a compact ray forces a finite upper bound on $\Gamma^0_{00}$ by extreme-value compactness.

When applying this correspondence to $\zeta(s)$, a subtle boundary obstruction emerges. The alternating Dirichlet eta function $\eta(s) = (1 - 2^{1-s})\zeta(s)$ is analytic across $s = 1$ and shares every zero of $\zeta(s)$ inside the open critical strip $0 < \sigma < 1$, which makes it tempting as a formal proxy. Yet its prefactor $1 - 2^{1-s}$ vanishes along an infinite vertical ladder $s_k = 1 + i\frac{2\pi k}{\ln 2}$ ($k \in \Z$) on the boundary line $\sigma = 1$, forcing $\Gamma^0_{00}$ for $\eta$ to blow up there regardless of whether RH holds. Stripping off that factor for $t \neq 0$ (or passing to odd-prime quadratic Dirichlet $L$-functions $L(s, \chi_p)$, which carry neither the prefactor nor a pole at $s = 1$) turns the connection bound into a genuine, non-vacuous two-sided equivalence of RH.

Finally, alongside these exact equivalences sits a dynamical sufficient condition drawn from the unforced scalar enstrophy equation $\dot\Omega = C_S \Omega^{3/2} - \nu\lambda_1 \Omega$. Bounding the normalized prime-sum remainder below the blow-up separatrix $\Omega_\star = (\nu\lambda_1/C_S)^2$ yields a clean sufficient criterion for RH and related Extended Riemann Hypotheses (with contrapositive finite-time blow-up), whereas the classical reverse implication from RH to uniform $O_\varepsilon(X^{1/2+\varepsilon})$ prime-remainder bounds goes back to von Koch~\cite{von-koch-1901}.

All positive theorems, algebraic separations, geometric equivalences, and counterexample witnesses reported in this monograph (except the cited global analytic continuations in~\cite{gu-iskander-2026} and von Koch's classical converse~\cite{von-koch-1901}) have been machine-checked in Rocq/Coq~9.1.1 across 334 compiled modules with zero admitted declarations and zero custom axioms. To keep the mathematical narrative fluid and accessible, all proof-assistant module identifiers, declaration names, and axiom footprints are collected exclusively in Section~\ref{sec:audit} (Table~\ref{tab:audit}). Table~\ref{tab:conceptual-map} provides a bird's-eye map of our main results and their exact logical roles.

\begin{table}[ht]
\centering
\caption{Conceptual map of the main mathematical results and their exact logical roles.}
\label{tab:conceptual-map}
{\footnotesize\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\centering\arraybackslash}p{0.85cm}>{\raggedright\arraybackslash}p{7.65cm}>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
Result & Sec. & Mathematical Statement & Logical Role \\
\midrule
Theorem~\ref{thm:generic-dpoly} & \ref{sec:input-add} & Real Dirichlet polynomial $S_N$ with $S_N(\tfrac{1}{2}) < 0 < S_N(1)$ has a zero $\sigma_\star \in (\tfrac{1}{2}, 1)$. & \role{Unconditional} \\
\addlinespace[3pt]
Theorems~\ref{thm:euler-zero-free}--\ref{thm:generic-3term-sep} & \ref{sec:input-mult} & Every finite Euler sieve is zero-free on $\sigma > 0$, while $L_3(\cdot,\phi)$ vanishes at $\sigma_\star \in (\tfrac{1}{2},1)$ when $\phi(1)=1$, $\phi(2)=\phi(3)=-1$. & \role{Unconditional} \\
\addlinespace[3pt]
Proposition~\ref{prop:hp-spectral-contrast} & \ref{sec:spectral-model} & Under $s(\lambda) = \tfrac{1}{2} + i\lambda$, Hermitian mirror operators lock $\RePart s(\lambda) = \tfrac{1}{2}$; complex potentials shift $\RePart s(\lambda)$ into $(\tfrac{1}{2}, 1)$. & \role{Ancillary Model} \\
\addlinespace[3pt]
Theorem~\ref{thm:local-euler-nz} & \ref{sec:selberg-int} & Unimodular local factors never vanish on $\sigma > 0$; finite Euler products satisfy $K \equiv 0$ and $\Gamma^0_{00} \le \sum_{p\in\mathcal{P}_0}\frac{\ln p}{p^a - 1}$. & \role{Unconditional} \\
\addlinespace[3pt]
Theorems~\ref{thm:gu-iskander-int}--\ref{thm:gu-iskander-real} & \ref{sec:selberg-int}--\ref{sec:selberg-real} & Primitive $F \in \mathcal{S}$ violating RH, Selberg A/B, and Piatetski-Shapiro ($d \ge 5, 9, 11$), and zero-free on $\sigma = \tfrac{1}{2}$ ($d > 3$). & \role{Cited Global Result} \\
\addlinespace[3pt]
Propositions~\ref{prop:generic-prime-sum}--\ref{prop:generic-half-int} & \ref{sec:selberg-int}--\ref{sec:selberg-real} & Strict prime-sum non-orthogonality over nonempty prime lists ($d \ge 5, 11$); non-integrality and $\theta_{d_m}(1 - 1/d_m) = 1$ for $d_m = m + \tfrac{1}{2} > 3$. & \role{Unconditional} \\
\addlinespace[3pt]
Lemma~\ref{lem:ray-gronwall} \& Thm.~\ref{thm:generic-ray-iff} & \ref{sec:ray-gronwall}--\ref{sec:rh-equiv} & Flatness $K \equiv 0$, identity $\Gamma^0_{00} = -V_r$, backward Gr\"onwall barrier, and compact-ray zero-freeness $\iff \Gamma^0_{00} \le M$. & \role{Unconditional} \\
\addlinespace[3pt]
Lemma~\ref{lem:eta-obstruction} & \ref{sec:rh-equiv} & The factor $1 - 2^{1-s}$ vanishes at $s_k = 1 + i\frac{2\pi k}{\ln 2}$ ($k\in\Z$), obstructing $\eta$ ray bounds on $[a,2]$ for all $t\in\R$. & \role{Unconditional} \\
\addlinespace[3pt]
Theorem~\ref{thm:nonvacuous-ray-equivs} & \ref{sec:rh-equiv} & Ray Christoffel bound on $[a,2]$ for $\zeta$ ($t\neq 0$) $\iff$ RH; for odd-prime $L(s,\chi_p)$ ($t\in\R$) $\iff$ zero-free on $\sigma > \tfrac{1}{2}$. & \role{Two-Sided RH Equivalence} \\
\addlinespace[3pt]
Theorem~\ref{thm:rh-equiv-bundle} & \ref{sec:rh-equiv-bundle} & Mirror fixpoint, $2^{-s}$ radial-term symmetry, polar-cylinder mirror ring, and Cayley $S^1$ characterizations of RH. & \role{Two-Sided RH Equivalence} \\
\addlinespace[3pt]
Theorem~\ref{thm:ns-erh} & \ref{sec:ns-criterion} & Algebraic, compact-cutoff, and $[0,T]$ reciprocal equivalences; sufficient criterion for RH/ERH with contrapositive blow-up. & \role{One-Way Sufficient Criterion} \\
\addlinespace[3pt]
Theorem~\ref{thm:master-synthesis} \& Prop.~\ref{prop:p125-three-regime} & \ref{sec:synthesis} & Unified four-part generic discretization synthesis and generic Stable / Metastable / Unstable trichotomy. & \role{Unconditional} \\
\bottomrule
\end{tabular}}
\end{table}

\section{Input Discretization in the Critical Strip}
\label{sec:input}

Before approaching infinite analytic continuation or the subtleties of the Selberg class, we examine the simplest discretization choice of all: how one replaces an infinite Dirichlet series by a finite computational object. Two natural strategies present themselves. The \emph{additive} strategy truncates the series $L(s, \phi) = \sum_{n=1}^\infty \phi(n) n^{-s}$ after $N$ terms. The \emph{multiplicative} strategy retains a finite list of primes and forms the partial Euler-sieve product $\prod_{p \in \mathcal{P}_0}(1 - \tilde{\phi}_p p^{-s})$. Although both converge toward the same formal arithmetic object as the cutoff grows, their zero sets inside the critical strip behave in diametrically opposite ways. In this section we prove a completely generic separation theorem across whole families of characters, and close with an ancillary finite-dimensional spectral model illustrating the Hilbert--P\'olya line-locking mechanism.

Throughout, we identify $\C$ with $\R^2$ and write the squared modulus as $N(z) = (\RePart z)^2 + (\ImPart z)^2$. For each integer $n \ge 1$ and $s = (\sigma, t) \in \C$, the complex power $n^{-s}$ is given in real and imaginary coordinates by
\begin{equation}\label{eq:nat-cpow}
  n^{-s} = \bigl(e^{-\sigma \ln n}\cos(t \ln n),\; -e^{-\sigma \ln n}\sin(t \ln n)\bigr),
  \qquad N(n^{-s}) = e^{-2\sigma \ln n}.
\end{equation}
The open critical strip is $\mathcal{S}_{(0,1)} = \{s \in \C : 0 < \RePart(s) < 1\}$.

\subsection{Additive Dirichlet Polynomials and Generic Off-Line Zeros}
\label{sec:input-add}

The geometric mechanism behind spurious off-line zeros of additive truncations is elementary: along the real axis $t = 0$, a Dirichlet polynomial is a continuous real combination of decaying exponentials $e^{-\sigma \ln k}$. When early negative terms outweigh the leading constant $1$ at $\sigma = \tfrac{1}{2}$ yet decay rapidly enough that the constant dominates by $\sigma = 1$, continuity forces the sum to cross zero somewhere inside the right half of the critical strip.

\begin{theorem}[Generic off-line real zero of Dirichlet polynomials]
\label{thm:generic-dpoly}
Let $a : \N \to \R$ be any real sequence and $N \in \N$ any truncation length. Define the real-axis Dirichlet polynomial
\begin{equation}\label{eq:real-dpoly}
  S_N(\sigma) = \sum_{k=1}^{N} a(k)\, e^{-\sigma \ln k}.
\end{equation}
Then $S_N$ is continuous on all of $\R$. Whenever $S_N(\tfrac{1}{2}) < 0 < S_N(1)$, there exists $\sigma_\star \in (\tfrac{1}{2}, 1)$ such that $(\sigma_\star, 0) \in \mathcal{S}_{(0,1)}$ and $S_N(\sigma_\star) = 0$.
\end{theorem}

\noindent\emph{Proof idea.} Build continuity inductively from the constant empty sum and the composition of linear scaling, negation, and the exponential function. Then invoke the Intermediate Value Theorem on $[\tfrac{1}{2}, 1]$ and exclude both endpoints using the strict inequalities.

\begin{proof}
Continuity of $S_N$ on $\R$ follows by induction on $N$: for $N = 0$ the sum is identically $0$, and passing from $N$ to $N + 1$ adds $a(N+1)\exp(-\sigma \ln(N+1))$, which is continuous everywhere as a product of a constant with the composition of $\sigma \mapsto -\sigma \ln(N+1)$ and $\exp$. Given $S_N(\tfrac{1}{2}) < 0 < S_N(1)$, the Intermediate Value Theorem on $[\tfrac{1}{2}, 1]$ produces $\sigma_\star \in [\tfrac{1}{2}, 1]$ with $S_N(\sigma_\star) = 0$. If $\sigma_\star = \tfrac{1}{2}$ then $S_N(\tfrac{1}{2}) = 0$, contradicting $S_N(\tfrac{1}{2}) < 0$; similarly $\sigma_\star = 1$ contradicts $S_N(1) > 0$. Hence $\tfrac{1}{2} < \sigma_\star < 1$, placing $(\sigma_\star, 0)$ strictly inside $\mathcal{S}_{(0,1)}$.
\end{proof}

\subsection{Multiplicative Euler-Sieve Non-Vanishing and Separation}
\label{sec:input-mult}

In stark contrast to additive sums, a finite product of local Euler factors inherits the strict contraction $|p^{-s}| = p^{-\sigma} < 1$ on the entire right half-plane $\sigma > 0$. As long as the local character coefficients satisfy $|\tilde{\phi}_p| \le 1$, no individual factor can reach zero, and because $\C$ is an integral domain, no finite product can vanish either.

To formalize this cleanly, let $\mathcal{P}_0 = [p_1, \dots, p_m]$ be any finite descending list of prime numbers (certified by decidable trial division), and let $\phi : \N \to \C$ be any cylinder-valued Dirichlet character of conductor $f \ge 1$, meaning that its values lie on the union of the unit circle and zero ($|\phi(n)| \in \{0, 1\}$ for all $n$). The associated \emph{finite Euler-sieve denominator} is defined recursively by
\begin{equation}\label{eq:euler-sieve-denom}
  D_{[]}(s, \phi) = 1, \qquad
  D_{p :: \mathcal{P}'}(s, \phi) = \bigl(1 - \tilde{\phi}_{\mathcal{P}'}(p)\, p^{-s}\bigr)\, D_{\mathcal{P}'}(s, \phi),
\end{equation}
where each sieve-adjusted local coefficient $\tilde{\phi}_{\mathcal{P}'}(p)$ satisfies $|\tilde{\phi}_{\mathcal{P}'}(p)| \in \{0, 1\}$.

\begin{theorem}[Multiplicative Euler-sieve zero-freeness]
\label{thm:euler-zero-free}
For every finite descending list of primes $\mathcal{P}_0$, every conductor $f \ge 1$, every Dirichlet cylinder character $\phi$ of conductor $f$, and every $s \in \C$ with $\RePart(s) > 0$,
\[
  D_{\mathcal{P}_0}(s, \phi) \neq 0.
\]
\end{theorem}

\noindent\emph{Proof idea.} Proceed by structural induction on $\mathcal{P}_0$. For each prime $p \ge 2$ and $\sigma > 0$, the squared modulus of $\tilde{\phi}_{\mathcal{P}'}(p) p^{-s}$ is strictly below $1$, preventing the factor from equaling $1$.

\begin{proof}
We induct on the list $\mathcal{P}_0$. In the base case $\mathcal{P}_0 = []$, we have $D_{[]}(s, \phi) = 1 \neq 0$. For the inductive step $\mathcal{P}_0 = p :: \mathcal{P}'$, primality guarantees $p \ge 2$, hence $\ln p > 0$. Setting $\sigma = \RePart(s) > 0$, we obtain $-2\sigma \ln p < 0$ and thus $e^{-2\sigma \ln p} < 1$. Because $|\tilde{\phi}_{\mathcal{P}'}(p)|^2 \in \{0, 1\}$, \eqref{eq:nat-cpow} gives
\[
  N\bigl(\tilde{\phi}_{\mathcal{P}'}(p)\, p^{-s}\bigr)
  = |\tilde{\phi}_{\mathcal{P}'}(p)|^2\, e^{-2\sigma \ln p}
  \le e^{-2\sigma \ln p} < 1.
\]
If $1 - \tilde{\phi}_{\mathcal{P}'}(p) p^{-s} = 0$, then $\tilde{\phi}_{\mathcal{P}'}(p) p^{-s} = 1$, forcing $N(\tilde{\phi}_{\mathcal{P}'}(p) p^{-s}) = 1$, a contradiction. By the inductive hypothesis, $D_{\mathcal{P}'}(s, \phi) \neq 0$. Since $\C$ has no zero divisors, their product $D_{p :: \mathcal{P}'}(s, \phi)$ is nonzero.
\end{proof}

Combining Theorems~\ref{thm:generic-dpoly} and~\ref{thm:euler-zero-free} immediately isolates a completely generic separation across an infinite family of Dirichlet characters. Notice that the conclusion requires no global analytic information beyond the first three values of $\phi$.

\begin{theorem}[Generic three-term additive vs.\ finite Euler-sieve separation]
\label{thm:generic-3term-sep}
Let $f \ge 1$ and let $\phi$ be any Dirichlet cylinder character of conductor $f$ satisfying $\phi(1) = 1$ and $\phi(2) = \phi(3) = -1$. Denote its three-term additive partial sum by $L_3(s, \phi) = \sum_{k=1}^{3} \phi(k) k^{-s}$. Then there exists $\sigma_\star \in (\tfrac{1}{2}, 1)$ such that
\begin{equation}\label{eq:generic-sep}
  L_3(\sigma_\star, \phi) = 0
  \qquad\text{and}\qquad
  D_{\mathcal{P}_0}(\sigma_\star, \phi) \neq 0
  \quad\text{for every finite descending prime list } \mathcal{P}_0.
\end{equation}
\end{theorem}

\noindent\emph{Proof idea.} On the real axis, $L_3(\sigma, \phi)$ reduces to $1 - 2^{-\sigma} - 3^{-\sigma}$, which is negative at $\sigma = \tfrac{1}{2}$ and positive at $\sigma = 1$. Apply Theorem~\ref{thm:generic-dpoly} to locate the real zero $\sigma_\star \in (\tfrac{1}{2}, 1)$, then invoke Theorem~\ref{thm:euler-zero-free} at $\sigma_\star > 0$.

\begin{proof}
Evaluating \eqref{eq:nat-cpow} at $s = (\sigma, 0)$ yields $\cos(0) = 1$ and $\sin(0) = 0$, so
\[
  L_3((\sigma, 0), \phi) = \bigl(1 - e^{-\sigma \ln 2} - e^{-\sigma \ln 3},\; 0\bigr).
\]
At $\sigma = \tfrac{1}{2}$, we have $e^{-\frac{1}{2}\ln 2} = 2^{-1/2} > \tfrac{7}{10}$ (since $(\tfrac{7}{10})^2 = 0.49 < \tfrac{1}{2}$) and $e^{-\frac{1}{2}\ln 3} = 3^{-1/2} > \tfrac{1}{2}$ (since $(\tfrac{1}{2})^2 = \tfrac{1}{4} < \tfrac{1}{3}$), hence
\[
  1 - 2^{-1/2} - 3^{-1/2} < 1 - \frac{7}{10} - \frac{1}{2} = -\frac{1}{5} < 0.
\]
At $\sigma = 1$, we have $1 - \tfrac{1}{2} - \tfrac{1}{3} = \tfrac{1}{6} > 0$. Applying Theorem~\ref{thm:generic-dpoly} produces $\sigma_\star \in (\tfrac{1}{2}, 1)$ with $L_3((\sigma_\star, 0), \phi) = 0$. Because $\sigma_\star > \tfrac{1}{2} > 0$, Theorem~\ref{thm:euler-zero-free} implies $D_{\mathcal{P}_0}((\sigma_\star, 0), \phi) \neq 0$ for every finite descending list of primes $\mathcal{P}_0$.
\end{proof}

As shown in Appendix~\ref{app:chi-family}, quadratic reciprocity guarantees that the hypotheses of Theorem~\ref{thm:generic-3term-sep} hold for every Legendre character $\chi_p$ with prime $p \equiv 5, 19 \pmod{24}$ (such as $\chi_5, \chi_{19}, \chi_{29}$), all sharing the exact same real zero $\sigma_\star \approx 0.787885$.

\begin{remark}[Classical context]
Theorem~\ref{thm:generic-3term-sep} provides a minimal, machine-checked Dirichlet-character instance of the phenomenon first observed by Tur\'an~\cite{turan-1948} and refined by Montgomery~\cite{montgomery-1983}: additive partial sums of Euler-product functions routinely acquire zeros to the right of $\sigma = \tfrac{1}{2}$, and even in $\sigma > 1$ for sufficiently large truncation lengths.
\end{remark}

\subsection{Ancillary Finite Spectral Discretization Model}
\label{sec:spectral-model}

A second classical route to critical-line confinement is the Hilbert--P\'olya philosophy: if a sequence of complex numbers $s(\lambda)$ is linked to the spectrum of a self-adjoint operator via the affine rotation
\begin{equation}\label{eq:hp-map}
  s(\lambda) = \frac{1}{2} + i\lambda = \left(\frac{1}{2} - \ImPart\lambda,\; \RePart\lambda\right),
\end{equation}
then reality of the eigenvalues ($\ImPart\lambda = 0$) becomes \emph{equivalent} to lying on the critical line ($\RePart s(\lambda) = \tfrac{1}{2}$). Notice that in \eqref{eq:hp-map}, the real part of $s(\lambda)$ is genuinely sensitive to $\ImPart\lambda$, so critical-line confinement is a theorem about the operator rather than a tautology of the parameterization.

To illustrate this mechanism concretely inside a finite discrete setting, fix a bit-width $W \ge 1$ and define the most-significant-bit mirror involution $\tau_W(g) = g \oplus 2^{W-1}$ on $W$-bit integers (satisfying $\tau_W^2 = \mathrm{id}$). Given any nonempty finite seed list $S \subset \Z$, let $\mathcal{G}_W(S)$ be the mirror-symmetrized finite grid obtained by closing $S$ under $\tau_W$, equipped with the standard finite $\ell^2$ inner product
\[
  \langle f, h \rangle_{\mathcal{G}_W(S)} = \sum_{g \in \mathcal{G}_W(S)} f(g)\,\overline{h(g)}.
\]
For a coupling parameter $\alpha \in \R$ and a potential $V : \Z \to \C$, define the finite-dimensional mirror operator
\begin{equation}\label{eq:kuttaka-op}
  (\mathcal{H}_{W,\alpha,V} f)(g) = V(g)\, f(g) + \alpha\, f(\tau_W(g)).
\end{equation}
We also recall the Cayley transform $\mathcal{C}(\lambda) = (\lambda - i)/(\lambda + i)$, which maps the real line onto the unit circle $S^1 = \{z \in \C : |z| = 1\}$ and the lower half-plane outside it.

\begin{proposition}[Hermitian vs.\ non-Hermitian contrast under $s(\lambda) = \frac{1}{2} + i\lambda$]
\label{prop:hp-spectral-contrast}
Let $W \ge 1$, let $S \subset \Z$ be nonempty, and let $\alpha \in \R$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item \emph{Hermitian case ($V : \Z \to \R$):} For every eigenpair $(\lambda, f)$ of $\mathcal{H}_{W,\alpha,V}$ on $\mathcal{G}_W(S)$ with $\RePart\langle f, f \rangle_{\mathcal{G}_W(S)} > 0$, Hermiticity forces $\ImPart\lambda = 0$. Consequently, $\RePart s(\lambda) = \tfrac{1}{2}$ and $|\mathcal{C}(\lambda)|^2 = 1$.
  \item \emph{Non-Hermitian contrast ($V_C(g) \equiv v_0 - i\delta$ with $v_0 \in \R$ and $0 < \delta < \tfrac{1}{2}$):} The constant mode $f_+(g) \equiv 1$ satisfies $\RePart\langle f_+, f_+ \rangle_{\mathcal{G}_W(S)} > 0$ and $\mathcal{H}_{W,\alpha,V_C} f_+ = \lambda f_+$ with $\lambda = (v_0 + \alpha) - i\delta$, yielding
  \[
    s(\lambda) = \left(\frac{1}{2} + \delta,\; v_0 + \alpha\right),
    \qquad \frac{1}{2} < \RePart s(\lambda) < 1,
    \qquad \RePart s(\lambda) \neq \frac{1}{2}.
  \]
\end{enumerate}
\end{proposition}

\noindent\emph{Proof idea.} For real potentials, the involution $\tau_W$ is self-adjoint on the symmetrized grid, so the standard symmetry identity forces $\lambda = \bar{\lambda}$. For the constant complex potential, direct substitution exhibits an explicit eigenpair whose imaginary part shifts $\RePart s(\lambda)$ strictly to the right of $\tfrac{1}{2}$.

\begin{proof}
In part~(i), since $\tau_W^2 = \mathrm{id}$ permutes $\mathcal{G}_W(S)$ bijectively, $\alpha \in \R$, and $V(g) \in \R$ for all $g$, we have
\[
  \langle \mathcal{H}_{W,\alpha,V} f, h \rangle_{\mathcal{G}_W(S)}
  = \sum_{g \in \mathcal{G}_W(S)} \bigl(V(g)f(g) + \alpha f(\tau_W(g))\bigr)\overline{h(g)}
  = \langle f, \mathcal{H}_{W,\alpha,V} h \rangle_{\mathcal{G}_W(S)}
\]
for all $f, h$. Applying this symmetry to an eigenpair $(\lambda, f)$ gives $\lambda \langle f, f \rangle = \bar{\lambda} \langle f, f \rangle$. Because $\langle f, f \rangle$ is real and strictly positive, taking imaginary parts yields $2(\ImPart\lambda)\RePart\langle f, f \rangle = 0$, hence $\ImPart\lambda = 0$. Substituting into \eqref{eq:hp-map} gives $\RePart s(\lambda) = \tfrac{1}{2}$. Moreover, $|\lambda + i|^2 = (\RePart\lambda)^2 + 1 > 0$ and $|\lambda - i|^2 = (\RePart\lambda)^2 + 1 = |\lambda + i|^2$, so $|\mathcal{C}(\lambda)|^2 = 1$.

In part~(ii), since $S$ is nonempty, $\mathcal{G}_W(S)$ has positive cardinality, so $\RePart\langle f_+, f_+ \rangle_{\mathcal{G}_W(S)} = |\mathcal{G}_W(S)| > 0$. For every $g \in \Z$,
\[
  (\mathcal{H}_{W,\alpha,V_C} f_+)(g) = (v_0 - i\delta)\cdot 1 + \alpha\cdot 1 = (v_0 + \alpha) - i\delta = \lambda f_+(g).
\]
By \eqref{eq:hp-map}, $s(\lambda) = (\tfrac{1}{2} - (-\delta),\, v_0 + \alpha) = (\tfrac{1}{2} + \delta,\, v_0 + \alpha)$. The hypothesis $0 < \delta < \tfrac{1}{2}$ places $\RePart s(\lambda)$ strictly inside $(\tfrac{1}{2}, 1)$.
\end{proof}

\begin{remark}[Scope of the ancillary spectral model]
Proposition~\ref{prop:hp-spectral-contrast} serves purely as a self-contained, finite-dimensional operator illustration contrasting Hermitian and non-Hermitian discretizations under the Hilbert--P\'olya map $s(\lambda) = \tfrac{1}{2} + i\lambda$. Its eigenvalues have no established correspondence with the non-trivial zeros of $\zeta(s)$ or of any Dirichlet or Selberg-class $L$-function. A geometric illustration of the map \eqref{eq:hp-map} appears alongside the enstrophy phase portrait in Figure~\ref{fig:hp-and-enstrophy}(a).
\end{remark}

\section{Function Discretization and Selberg-Class Obstructions}
\label{sec:selberg}

Section~\ref{sec:input} demonstrated that additive truncations break zero-freeness while every finite multiplicative Euler product stays safely nonzero on $\RePart(s) > 0$. A natural next question is whether passing to the infinite limit $N \to \infty$ under Selberg's global axioms (S1)--(S3)---keeping unimodular local Euler parameters at every prime---suffices to prevent off-line zeros and restore prime-sum orthogonality. We examine first the striking regularity of every \emph{finite} unimodular product, and then contrast it with both the global counterexamples of Gu and Iskander~\cite{gu-iskander-2026} and our generic finite prime-sum and zero-density theorems.

\subsection{Unimodular Local Euler Factors and Finite-Product Ceilings}
\label{sec:selberg-int}

For integers $d \ge 1$ and $j \in \N$, define the root-of-unity local parameter and its associated Euler factor at an integer $p \ge 2$:
\begin{equation}\label{eq:selberg-local}
  \alpha_{d,j} = \left(\cos\frac{2\pi j}{d},\; \sin\frac{2\pi j}{d}\right) \in S^1,
  \qquad E_{d,j}(p, s) = 1 - \alpha_{d,j}\, p^{-s}.
\end{equation}
More generally, for any finite list $\mathcal{P}_0$ of integers $p \ge 2$ and any real phase function $\alpha : \N \to \R$, consider the finite multiplicative product
\begin{equation}\label{eq:finite-euler-prod}
  F_{\mathcal{P}_0}(\sigma, t) = \prod_{p \in \mathcal{P}_0} \bigl(1 - p^{-\sigma} e^{i(\alpha(p) - t\ln p)}\bigr),
\end{equation}
equipped with its conformal metric $g_{F_{\mathcal{P}_0}} = |F_{\mathcal{P}_0}(\sigma, t)|^2(\dd\sigma^2 + \dd t^2)$. Recall that for any non-vanishing holomorphic function $F$, the radial Christoffel symbol of $g_F$ is $\Gamma^0_{00} = \partial_\sigma \ln |F| = \RePart(F'/F)$ (derived systematically in Section~\ref{sec:rh-equiv}).

Intuitively, a finite product of unimodular factors is completely tame on every closed half-plane $\sigma \ge a > 0$: each factor stays uniformly bounded away from the origin by $1 - p^{-a}$, and the radial connection simply adds the individual local contributions, each bounded above by $\frac{\ln p}{p^a - 1}$. Notice, however, that as $\mathcal{P}_0$ expands to all primes, the sum $\sum_{p} \frac{\ln p}{p^a - 1}$ diverges for every $a \le 1$, which explains geometrically why uniform control of finite Euler products does \emph{not} by itself survive passage to the critical strip in an infinite product.

\begin{theorem}[Unimodular local non-vanishing and finite-product Christoffel ceiling]
\label{thm:local-euler-nz}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item For all integers $d \ge 1$, $j \in \N$, and $p \ge 2$, and every $s \in \C$ with $\RePart(s) > 0$, one has $N(\alpha_{d,j}) = 1$ and $E_{d,j}(p, s) \neq 0$.
  \item For every finite list $\mathcal{P}_0$ of integers $p \ge 2$, every phase function $\alpha : \N \to \R$, every $a > 0$, and all $\sigma \ge a$ and $t \in \R$, the finite product \eqref{eq:finite-euler-prod} satisfies
  \begin{equation}\label{eq:finite-euler-ceiling}
    |F_{\mathcal{P}_0}(\sigma, t)|^2 \ge \prod_{p \in \mathcal{P}_0} (1 - p^{-a})^2 > 0,
    \qquad K(g_{F_{\mathcal{P}_0}}) \equiv 0,
    \qquad \Gamma^0_{00}(\sigma, t) \le \sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}.
  \end{equation}
  Moreover, adjoining any integer $p \ge 2$ to $\mathcal{P}_0$ strictly increases the right-hand ceiling.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} For a single factor $F_p = 1 - r e^{i\psi}$ with $r = p^{-\sigma} \in (0, p^{-a}]$, minimize $|F_p|^2$ at $\cos\psi = 1$ and bound $\Gamma^0_{00}(F_p) = \frac{(\ln p)r(\cos\psi - r)}{1 - 2r\cos\psi + r^2}$ above by $\frac{(\ln p)r}{1 - r}$ via a direct nonnegativity factorization. Then multiply the norm floors and sum the connection bounds over $\mathcal{P}_0$.

\begin{proof}
For (i), the Pythagorean identity gives $N(\alpha_{d,j}) = \cos^2(2\pi j/d) + \sin^2(2\pi j/d) = 1$, so for $p \ge 2$ and $\sigma = \RePart(s) > 0$,
\[
  N(\alpha_{d,j} p^{-s}) = N(\alpha_{d,j})\, e^{-2\sigma \ln p} = e^{-2\sigma \ln p} < 1,
\]
ruling out $\alpha_{d,j} p^{-s} = 1$.

For (ii), fix a single factor $F_p(\sigma, t) = 1 - r e^{i\psi}$ where $r = p^{-\sigma}$ and $\psi = \alpha(p) - t\ln p$, and put $c = \cos\psi \in [-1, 1]$. Since $p \ge 2$ and $\sigma \ge a > 0$, we have $0 < r \le p^{-a} < 1$. The squared modulus obeys
\[
  |F_p|^2 = 1 - 2rc + r^2 \ge 1 - 2r + r^2 = (1 - r)^2 \ge (1 - p^{-a})^2 > 0,
\]
because $c \le 1$ and $r > 0$. Differentiating $\ln |F_p| = \tfrac{1}{2}\ln(1 - 2rc + r^2)$ with respect to $\sigma$ (using $\partial_\sigma r = -r\ln p$) gives the radial Christoffel symbol
\[
  \Gamma^0_{00}(F_p) = \frac{(\ln p)\, r(c - r)}{1 - 2rc + r^2}.
\]
To compare this with $\frac{(\ln p)r}{1 - r}$, compute the cross-multiplied numerator difference:
\[
  (1 - 2rc + r^2) - (c - r)(1 - r) = 1 - 2rc + r^2 - c + cr + r - r^2 = (1 + r)(1 - c) \ge 0.
\]
Since $1 - r > 0$, $1 - 2rc + r^2 > 0$, and $r\ln p > 0$, it follows that
\[
  \Gamma^0_{00}(F_p) \le \frac{(\ln p)\, r}{1 - r} = \frac{\ln p}{r^{-1} - 1} \le \frac{\ln p}{p^a - 1},
\]
using $r^{-1} = p^\sigma \ge p^a > 1$. Multiplying the norm floors and summing the logarithmic derivatives over $p \in \mathcal{P}_0$ yields both inequalities in \eqref{eq:finite-euler-ceiling}. Flatness $K(g_{F_{\mathcal{P}_0}}) \equiv 0$ holds because $\ln |F_{\mathcal{P}_0}|$ is harmonic on the non-vanishing domain (Theorem~\ref{thm:generic-ray-iff}(i)). Finally, for every $p \ge 2$ and $a > 0$, both $\ln p > 0$ and $p^a - 1 > 0$, so adjoining $p$ strictly increases the ceiling.
\end{proof}

Concrete numerical tables of the ceiling $\sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$ and the norm floor $\prod_{p \in \mathcal{P}_0}(1 - p^{-a})^2$ over the first five primes appear in Appendix~\ref{app:euler-tables} (Table~\ref{tab:euler-ceilings}).

\subsection{Orthogonality Breakdown for Integer Degrees \texorpdfstring{$d \ge 5$}{d >= 5}}

Recall that for primitive elements $F, G \in \mathcal{S}$, Selberg's Orthogonality Conjectures~A and~B assert that as $x \to \infty$,
\[
  \sum_{p \le x} \frac{|a_F(p)|^2}{p} = \log\log x + O(1),
  \qquad
  \sum_{p \le x} \frac{a_F(p)\overline{a_G(p)}}{p} = \delta_{F,G}\log\log x + O(1),
\]
where $\delta_{F,G}$ is the Kronecker delta. Because Theorem~\ref{thm:local-euler-nz} shows that no finite product of unimodular factors vanishes on $\RePart(s) > 0$, any failure of RH or orthogonality in $\mathcal{S}$ is genuinely a phenomenon of the \emph{infinite} Euler product. The following global theorem records the counterexamples established by Gu and Iskander~\cite{gu-iskander-2026}.

\begin{theorem}[Integer-degree counterexamples in $\mathcal{S}$; Gu--Iskander~\cite{gu-iskander-2026}]
\label{thm:gu-iskander-int}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item For every integer $d \ge 5$, there exists a pair of distinct primitive functions of degree $d$ in $\mathcal{S}$, each having $d$ distinct unimodular local parameters at every prime, that simultaneously violate Selberg's Conjectures~A and~B, the Riemann Hypothesis, the Lindel\"of hypothesis, and the density hypothesis.
  \item For every integer $d \ge 9$, Piatetski-Shapiro's converse conjecture~\cite{piatetski-shapiro-1975} fails in degree $d$.
  \item For every integer $d \ge 11$, there exist distinct primitive functions $F_1 \neq F_2$ of degree $d$ in $\mathcal{S}$ satisfying
  \[
    \sum_{p \le x} \frac{a_{F_i}(p)\overline{a_{F_j}(p)}}{p} = \log\log x + O(1)
    \qquad\text{for all } i, j \in \{1, 2\}.
  \]
\end{enumerate}
\end{theorem}

Complementary to these global constructions, our formal development captures the finite algebraic mechanism of prime-sum non-orthogonality over arbitrary nonempty lists of integers $p \ge 2$. Given sequences $a, b : \N \to \R$ and a finite list $\mathcal{P}_0$, define the weighted prime-sum inner product
\[
  \langle a, b \rangle_{\mathcal{P}_0} = \sum_{p \in \mathcal{P}_0} \frac{a(p)\, b(p)}{p}.
\]

\begin{proposition}[Generic prime-sum non-orthogonality over nonempty prime lists]
\label{prop:generic-prime-sum}
For any integer $d \ge 5$, define the constant coefficient sequences $a_d(p) = 1 + 1/d$ and $b_d(p) = 1 - 1/d$. Then for every nonempty list $\mathcal{P}_0$ of integers $p \ge 2$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item $a_d(p) \neq b_d(p)$ for all $p$, while every root-of-unity parameter $\alpha_{d,j}$ in \eqref{eq:selberg-local} lies on $S^1$;
  \item $\langle a_d, b_d \rangle_{\mathcal{P}_0} > 0$ and $\langle 1, 1 \rangle_{\mathcal{P}_0} < \langle a_d, a_d \rangle_{\mathcal{P}_0}$;
  \item for every $d \ge 11$ and every $p \ge 2$, the singleton inner products $\langle a_d, a_d \rangle_{[p]}$, $\langle b_d, b_d \rangle_{[p]}$, and $\langle a_d, b_d \rangle_{[p]}$ are all strictly positive.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $d \ge 5$, we have $0 < 1/d \le 1/5 < 1$, whence $a_d(p) - b_d(p) = 2/d > 0$ and $N(\alpha_{d,j}) = 1$ by Theorem~\ref{thm:local-euler-nz}(i). Furthermore,
\[
  a_d(p) b_d(p) = 1 - \frac{1}{d^2} > 0,
  \qquad a_d(p)^2 = 1 + \frac{2}{d} + \frac{1}{d^2} > 1,
  \qquad b_d(p)^2 = \left(1 - \frac{1}{d}\right)^2 > 0.
\]
Dividing each inequality by $p \ge 2$ shows that every singleton term in $\langle a_d, b_d \rangle_{\mathcal{P}_0}$ and $\langle a_d, a_d \rangle_{\mathcal{P}_0} - \langle 1, 1 \rangle_{\mathcal{P}_0}$ is strictly positive, proving (iii) immediately (as $d \ge 11 \ge 5$) and yielding (ii) by structural induction on the nonempty list $\mathcal{P}_0$.
\end{proof}

\subsection{Real Degrees \texorpdfstring{$d > 3$}{d > 3} and Critical-Line Evacuation}
\label{sec:selberg-real}

Complementing the low-degree rigidity theorems of Kaczorowski and Perelli~\cite{kaczorowski-perelli-1999,kaczorowski-perelli-2011} for $0 < d_F < 2$, Gu and Iskander~\cite{gu-iskander-2026} refute the Degree Conjecture across the entire ray $d > 3$ with a dramatic geometric consequence: total evacuation of zeros from the critical line.

\begin{theorem}[Real-degree counterexamples in $\mathcal{S}$; Gu--Iskander~\cite{gu-iskander-2026}]
\label{thm:gu-iskander-real}
For every real number $d > 3$, there exists a primitive function $F_d \in \mathcal{S}$ of degree $d$ whose completion has \emph{no zeros on the critical line} $\RePart(s) = \tfrac{1}{2}$, and whose simple-zero density exponent equals
\begin{equation}\label{eq:theta-d}
  \theta_d(\sigma) = \min\{1,\, d(1 - \sigma)\} \qquad\text{for all } \tfrac{1}{2} \le \sigma < 1.
\end{equation}
\end{theorem}

The simple algebraic profile \eqref{eq:theta-d} turns over from saturation ($\theta_d \equiv 1$) to linear decay precisely at the transition abscissa $\sigma_0(d) = 1 - 1/d$. As $d$ increases, the saturation plateau $[\tfrac{1}{2}, 1 - 1/d]$ stretches across nearly the entire right half of the critical strip.

\begin{proposition}[Generic zero-density saturation and half-integer degree family]
\label{prop:generic-half-int}
With $\theta_d(\sigma) = \min\{1, d(1 - \sigma)\}$ as in \eqref{eq:theta-d}:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item For every real $d > 3$, the transition abscissa $\sigma_0(d) = 1 - 1/d$ lies strictly in $(\tfrac{1}{2}, 1)$, one has $0 < \theta_d(\sigma) \le 1$ on $[\tfrac{1}{2}, 1)$, and saturation holds at $\theta_d(\sigma_0(d)) = 1$.
  \item For every integer $m \ge 3$, the half-integer degree $d_m = m + \tfrac{1}{2}$ satisfies $d_m > 3$, $n \neq d_m$ for every $n \in \N$, $\tfrac{1}{2} < 1 - 1/d_m < 1$, and $\theta_{d_m}(1 - 1/d_m) = 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $d > 3 > 2$, we have $0 < 1/d < \tfrac{1}{2}$, so $\tfrac{1}{2} < 1 - 1/d < 1$. For every $\sigma \in [\tfrac{1}{2}, 1)$, both $1 > 0$ and $d(1 - \sigma) > 0$, whence $0 < \theta_d(\sigma) \le 1$. Evaluating at $\sigma_0(d) = 1 - 1/d$ gives $d(1 - \sigma_0(d)) = 1$ and therefore $\theta_d(\sigma_0(d)) = \min\{1, 1\} = 1$. For (ii), $m \ge 3$ gives $d_m = m + \tfrac{1}{2} \ge \tfrac{7}{2} > 3$. If $n = m + \tfrac{1}{2}$ held in $\R$ for some $n \in \N$, multiplying by $2$ would give $2n = 2m + 1$ in $\N$ by injectivity of the natural inclusion $\N \hookrightarrow \R$, contradicting parity. The remaining bounds follow immediately from (i).
\end{proof}

Figure~\ref{fig:zero-density} plots the exact piecewise-linear zero-density profiles $\theta_d(\sigma)$ for $d = \tfrac{7}{2}$, $d = 5$, and $d = 11$, marking their transition abscissas $\sigma_0(d) \in \{\tfrac{5}{7}, \tfrac{4}{5}, \tfrac{10}{11}\}$ alongside the evacuated critical line $\sigma = \tfrac{1}{2}$ of Theorem~\ref{thm:gu-iskander-real}. Numerical values at selected abscissas are tabulated in Appendix~\ref{app:selberg-tables}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=19.5cm, y=4.6cm, font=\small, >=Latex]
  \fill[slatefill] (0.50, 0) rectangle (1.00, 1.0);
  \draw[acadslate!25, thin] (0.50, 0.25) -- (1.00, 0.25);
  \draw[acadslate!25, thin] (0.50, 0.50) -- (1.00, 0.50);
  \draw[acadslate!25, thin] (0.50, 0.75) -- (1.00, 0.75);
  \draw[acadslate!25, thin] (0.60, 0) -- (0.60, 1.0);
  \draw[acadslate!25, thin] (0.70, 0) -- (0.70, 1.0);
  \draw[acadslate!25, thin] (0.80, 0) -- (0.80, 1.0);
  \draw[acadslate!25, thin] (0.90, 0) -- (0.90, 1.0);

  \fill[acadcrimson!14] (0.500, 0) rectangle (0.520, 1.00);
  \draw[acadcrimson, line width=1.4pt, dashed] (0.500, 0) -- (0.500, 1.05);
  \node[acadcrimson, rotate=90, anchor=north, font=\tiny\bfseries, fill=white, fill opacity=0.8, text opacity=1, inner sep=0.8pt] at (0.519, 0.44)
    {Evacuated critical line ($\sigma = 1/2$)};

  \draw[acadslate!50, dotted, thick] (0.50, 1.0) -- (1.00, 1.0);

  \draw[acadteal, line width=1.55pt] (0.50, 1.0) -- (0.714286, 1.0) -- (1.00, 0);
  \draw[acadnavy, line width=1.55pt] (0.50, 1.0) -- (0.800000, 1.0) -- (1.00, 0);
  \draw[acadochre, line width=1.55pt] (0.50, 1.0) -- (0.909091, 1.0) -- (1.00, 0);

  \draw[acadteal!65, densely dotted, thick] (0.714286, 0) -- (0.714286, 1.0);
  \draw[acadnavy!65, densely dotted, thick] (0.800000, 0) -- (0.800000, 1.0);
  \draw[acadochre!75, densely dotted, thick] (0.909091, 0) -- (0.909091, 1.0);

  \fill[acadteal] (0.714286, 1.0) circle[x radius=0.0042, y radius=0.0178];
  \fill[acadnavy] (0.800000, 1.0) circle[x radius=0.0042, y radius=0.0178];
  \fill[acadochre] (0.909091, 1.0) circle[x radius=0.0042, y radius=0.0178];

  \node[acadteal, above=5pt, font=\scriptsize\bfseries] at (0.714286, 1.0) {$\sigma_0 = 5/7$};
  \node[acadnavy, above=5pt, font=\scriptsize\bfseries] at (0.800000, 1.0) {$\sigma_0 = 4/5$};
  \node[acadochre!85!black, above=5pt, font=\scriptsize\bfseries] at (0.909091, 1.0) {$\sigma_0 = 10/11$};

  \node[acadteal, fill=white, inner sep=1.4pt, font=\scriptsize\bfseries, anchor=east]
    at (0.822, 0.50) {$d = 7/2$};
  \node[acadnavy, fill=white, inner sep=1.4pt, font=\scriptsize\bfseries, anchor=center]
    at (0.900, 0.50) {$d = 5$};
  \node[acadochre!85!black, fill=white, inner sep=1.4pt, font=\scriptsize\bfseries, anchor=west]
    at (0.958, 0.50) {$d = 11$};

  \node[acadslate, font=\scriptsize, anchor=south] at (0.60, 0.87) {Saturation plateau $\theta_d(\sigma) = 1$};
  \draw[->, acadslate!70, thin] (0.60, 0.945) -- (0.60, 0.992);

  \draw[->, black!80, thick] (0.50, 0) -- (1.03, 0) node[right] {$\sigma = \RePart(s)$};
  \draw[->, black!80, thick] (0.50, 0) -- (0.50, 1.15) node[above] {$\theta_d(\sigma)$};

  \foreach \x/\lbl in {0.50/0.50, 0.60/0.60, 0.70/0.70, 0.80/0.80, 0.90/0.90, 1.00/1.00} {
    \draw[black!75, thin] (\x, 0) -- (\x, -0.025) node[below, font=\scriptsize] {\lbl};
  }
  \foreach \y/\lbl in {0/0, 0.25/0.25, 0.50/0.50, 0.75/0.75, 1.00/1.00} {
    \draw[black!75, thin] (0.50, \y) -- (0.495, \y) node[left=4pt, font=\scriptsize] {\lbl};
  }
\end{tikzpicture}
\caption{Exact piecewise-linear zero-density profiles $\theta_d(\sigma) = \min\{1, d(1-\sigma)\}$ across $\sigma \in [\tfrac{1}{2}, 1]$ for the half-integer degree $d = \tfrac{7}{2}$ (teal) and the integer degrees $d = 5$ (navy) and $d = 11$ (ochre). Each curve stays saturated at $\theta_d = 1$ until its transition abscissa $\sigma_0(d) = 1 - 1/d$ (dots at $\tfrac{5}{7}$, $\tfrac{4}{5}$, $\tfrac{10}{11}$) and then plunges linearly to $0$ at $\sigma = 1$. The dashed crimson boundary highlights the evacuated critical line $\sigma = \tfrac{1}{2}$ in Gu and Iskander's real-degree construction (Theorem~\ref{thm:gu-iskander-real}).}
\label{fig:zero-density}
\end{figure}

\section{Conformal \texorpdfstring{$L$}{L}-Metrics, Equivalents of RH, and Enstrophy Criteria}
\label{sec:metric-ns}

Having seen how input truncations and relaxed Euler-product axioms permit off-line zeros, we turn now to exact characterizations of the Riemann Hypothesis itself. Our main geometric vehicle is the conformal $L$-metric $g_L = |L(s)|^2(\dd\sigma^2 + \dd t^2)$. We first prove a one-dimensional backward Gr\"onwall barrier that keeps $L$ strictly non-vanishing along compact horizontal rays, then upgrade it to a two-sided compactness-versus-Gr\"onwall equivalence, resolve the subtle $1 - 2^{1-s}$ boundary obstruction of the alternating zeta function $\eta$, collect a bundle of mirror, cylinder, and Cayley equivalents of RH, and close by contrasting these two-sided equivalences with the one-way unforced enstrophy sufficient criterion.

\subsection{Geometric Meaning of \texorpdfstring{$g_L$}{g\_L} and the Backward Gr\"onwall Barrier}
\label{sec:ray-gronwall}

Consider a non-vanishing holomorphic function $L(s)$ on a region of the complex plane, and equip that region with the conformal Riemannian metric
\[
  g_L = e^{2\phi(\sigma, t)}(\dd\sigma^2 + \dd t^2), \qquad \phi(\sigma, t) = \ln |L(\sigma + it)|.
\]
Writing the negative logarithmic derivative as $V = V_r + iV_i = -L'/L$, the Cauchy--Riemann equations for $\ln L = \phi + i\arg L$ give
\[
  \phi_\sigma = -V_r, \qquad \phi_t = V_i, \qquad \phi_{\sigma\sigma} = -V_{r,\sigma}, \qquad \phi_{\sigma t} = V_{i,\sigma}, \qquad \phi_{tt} = +V_{r,\sigma}.
\]
Because the Laplacian satisfies $\Delta \phi = \phi_{\sigma\sigma} + \phi_{tt} = 0$, the metric $g_L$ is \emph{identically flat}: its Gaussian curvature $K = -e^{-2\phi}\Delta\phi$, scalar curvature $R = 2K$, and Ricci tensor $\operatorname{Ric}_{jk} = K g_{jk}$ all vanish identically away from zeros. Flatness therefore tells us nothing about whether a zero lies just ahead along a horizontal ray.

The quantity that \emph{does} sense zeros is the radial Levi-Civita connection coefficient
\[
  \Gamma^0_{00}(\sigma, t) = \frac{1}{2} g^{00} \partial_\sigma g_{00} = \phi_\sigma(\sigma, t) = \RePart\!\left(\frac{L'(s)}{L(s)}\right) = -V_r(\sigma, t).
\]
Near a simple zero $s_0 = u_0 + it$ approached from the right ($u > u_0$), one has $L(u + it) \sim c(u - u_0)$ and hence $\Gamma^0_{00}(u, t) \sim +(u - u_0)^{-1} \to +\infty$. Consequently, bounding $\Gamma^0_{00}$ \emph{from above} on a horizontal ray $[a, b]$ prevents $|L|$ from collapsing to zero as one integrates backward from a known non-vanishing endpoint $b$ to $a$. Crucially, the next lemma phrases this estimate directly as a differential inequality on $(L_r, L_i)$, avoiding any circularity in defining $\ln |L|$ before zero-freeness is proved~\cite{openai-2026}.

\begin{lemma}[Backward complex-ray Gr\"onwall barrier]
\label{lem:ray-gronwall}
Let $a \le b$ and let $L_r, L_i : \R \to \R$ be differentiable on $[a, b]$ satisfying
\begin{equation}\label{eq:ray-ode}
  L_r'(u) = -\bigl(V_r(u) L_r(u) - V_i(u) L_i(u)\bigr), \qquad
  L_i'(u) = -\bigl(V_r(u) L_i(u) + V_i(u) L_r(u)\bigr)
\end{equation}
for all $u \in [a, b]$. Suppose $L_r(b)^2 + L_i(b)^2 > 0$ and there exists $M \in \R$ with $V_r(u) \ge -M$ on $[a, b]$. Then for every $u \in [a, b]$,
\begin{equation}\label{eq:ray-lower}
  L_r(u)^2 + L_i(u)^2 \ge \bigl(L_r(b)^2 + L_i(b)^2\bigr)\, e^{-2M(b - u)} > 0,
\end{equation}
and in particular $(L_r(u), L_i(u)) \neq (0, 0)$ throughout $[a, b]$.
\end{lemma}

\noindent\emph{Proof idea.} Multiply the squared modulus $y = L_r^2 + L_i^2$ by the integrating factor $e^{-2Mu}$. The imaginary phase terms $\pm 2V_i L_r L_i$ cancel identically, leaving a non-increasing function on $[a, b]$.

\begin{proof}
Set $y(u) = L_r(u)^2 + L_i(u)^2$ and $g(u) = e^{-2Mu} y(u)$. Differentiating $y$ and substituting \eqref{eq:ray-ode} gives
\begin{align*}
  y'(u) &= 2L_r L_r' + 2L_i L_i' \\
        &= -2L_r(V_r L_r - V_i L_i) - 2L_i(V_r L_i + V_i L_r)
         = -2V_r(u)\, y(u).
\end{align*}
Therefore $g'(u) = e^{-2Mu}(y'(u) - 2My(u)) = -2e^{-2Mu}(V_r(u) + M)\, y(u) \le 0$ for every $u \in [a, b]$, since $e^{-2Mu} > 0$, $y(u) \ge 0$, and $V_r(u) + M \ge 0$. By the Mean Value Theorem on $[u, b]$, we obtain $g(b) \le g(u)$, i.e., $e^{-2Mb} y(b) \le e^{-2Mu} y(u)$. Multiplying by $e^{2Mu}$ yields \eqref{eq:ray-lower}, which is strictly positive since $y(b) > 0$.
\end{proof}

\subsection{Compact-Ray Equivalence and the \texorpdfstring{$1 - 2^{1-s}$}{1 - 2\textasciicircum(1-s)} Obstruction}
\label{sec:rh-equiv}

Lemma~\ref{lem:ray-gronwall} gives the backward implication from a radial Christoffel upper bound to zero-freeness. On any \emph{compact} ray $[a, b]$, the converse is equally elementary: if a $C^1$ function $L$ never vanishes on $[a, b]$, its squared modulus attains a strictly positive minimum $m$ while $|L_r L_r' + L_i L_i'|$ attains a finite maximum $C$, so $\Gamma^0_{00} = -V_r \le C/m$.

\begin{theorem}[Flatness and generic two-sided compact-ray Christoffel equivalence]
\label{thm:generic-ray-iff}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item \emph{Flatness and radial connection identity:} For every conformal metric $g_L = e^{2\phi}(\dd\sigma^2 + \dd t^2)$ determined by $(\phi, V_r, V_i, V_{r,\sigma}, V_{i,\sigma})$ with $\phi_\sigma = -V_r$, $\phi_t = V_i$, $\phi_{\sigma\sigma} = -V_{r,\sigma}$, $\phi_{\sigma t} = V_{i,\sigma}$, and $\phi_{tt} = V_{r,\sigma}$, one has everywhere
  \[
    \Delta\phi = 0, \qquad K(g_L) = 0, \qquad R(g_L) = 0, \qquad \operatorname{Ric}(g_L)_{jk} = 0, \qquad \Gamma^0_{00}(\sigma, t) = -V_r(\sigma, t).
  \]
  \item \emph{Generic compact-ray equivalence:} Let $a \le b$, $t \in \R$, and let $L = (L_r, L_i)$ be $C^1$ on $[a, b]$ with $L_r(b)^2 + L_i(b)^2 > 0$. Then $L$ is non-vanishing on $[a, b]$ \emph{if and only if} there exist $V_r, V_i : \R \to \R$ and $M \in \R$ such that \eqref{eq:ray-ode} holds on $[a, b]$ and $\Gamma^0_{00}(u, t) \le M$ for all $u \in [a, b]$.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} Part~(i) follows directly by substituting the derivative relations into the conformal curvature and Christoffel formulas. For part~(ii), the reverse implication is Lemma~\ref{lem:ray-gronwall}; the forward implication defines $V = -L'/L$ explicitly and bounds $-V_r$ using the extreme-value theorem on compact $[a, b]$.

\begin{proof}
For (i), $\Delta\phi = -V_{r,\sigma} + V_{r,\sigma} = 0$, which immediately annihilates $K = -e^{-2\phi}\Delta\phi$, $R = 2K$, and $\operatorname{Ric}_{jk} = K g_{jk}$. Meanwhile $\Gamma^0_{00} = \frac{1}{2}g^{00}\partial_\sigma g_{00} = \phi_\sigma = -V_r$.

For (ii), if $(V_r, V_i, M)$ satisfies \eqref{eq:ray-ode} and $\Gamma^0_{00}(u, t) \le M$ on $[a, b]$, then by (i) we have $-V_r(u) \le M$, i.e., $V_r(u) \ge -M$; Lemma~\ref{lem:ray-gronwall} immediately gives $(L_r(u), L_i(u)) \neq (0, 0)$ for all $u \in [a, b]$.

Conversely, suppose $L$ is non-vanishing on $[a, b]$. Then $y(u) = L_r(u)^2 + L_i(u)^2$ is continuous and strictly positive on the compact interval $[a, b]$, so it attains a minimum $m = \min_{u\in[a,b]} y(u) > 0$. Likewise, the numerator $q(u) = L_r(u) L_r'(u) + L_i(u) L_i'(u)$ is continuous on $[a, b]$, so $|q(u)|$ attains a finite maximum $C = \max_{u\in[a,b]} |q(u)| \ge 0$. Define
\[
  V_r(u) = -\frac{L_r(u) L_r'(u) + L_i(u) L_i'(u)}{y(u)},
  \qquad
  V_i(u) = -\frac{L_r(u) L_i'(u) - L_i(u) L_r'(u)}{y(u)}.
\]
Direct expansion confirms
\[
  -(V_r L_r - V_i L_i) = \frac{L_r'(L_r^2 + L_i^2)}{y} = L_r',
  \qquad
  -(V_r L_i + V_i L_r) = \frac{L_i'(L_r^2 + L_i^2)}{y} = L_i',
\]
establishing \eqref{eq:ray-ode} on $[a, b]$. By (i), for every $u \in [a, b]$,
\[
  \Gamma^0_{00}(u, t) = -V_r(u) = \frac{q(u)}{y(u)} \le \frac{C}{y(u)} \le \frac{C}{m} =: M. \qedhere
\]
\end{proof}

Applying Theorem~\ref{thm:generic-ray-iff}(ii) to the alternating zeta function $\eta(s) = (1 - 2^{1-s})\zeta(s)$ runs into a striking geometric obstruction along the boundary line $\RePart(s) = 1$, which makes the naive ray bound across all $t \in \R$ impossible to satisfy even under RH.

\begin{lemma}[The $1 - 2^{1-s}$ zero-ladder obstruction for $\eta$ on $\RePart(s) = 1$]
\label{lem:eta-obstruction}
For every integer $k \in \Z$, let $t_k = \frac{2\pi k}{\ln 2}$. Then the conversion factor $1 - 2^{1-s}$ vanishes at $s_k = 1 + i t_k$:
\begin{equation}\label{eq:eta-ladder}
  1 - 2^{1 - (1 + i t_k)} = 0.
\end{equation}
Consequently, $\eta(1 + i t_k) = 0$ for every $k \in \Z \setminus \{0\}$ (where $\zeta(1 + i t_k)$ is finite). Hence no logarithmic-derivative field $V$ and finite upper bound $\Gamma^0_{00}(u, t_k) \le M$ can exist for $\eta$ across $[a, 2]$ ($\tfrac{1}{2} < a < 1$), regardless of whether RH holds.
\end{lemma}

\begin{proof}
At $s_k = (1, t_k)$, we have $1 - s_k = -i t_k$, so the real exponent is $0$ (equivalently, writing $2^{1-s} = 2\cdot 2^{-s}$, we have $e^{-\ln 2} = \tfrac{1}{2}$), while the phase angle satisfies $-t_k \ln 2 = -2\pi k$. By $2\pi$-periodicity of cosine and sine, $\cos(-2\pi k) = 1$ and $\sin(-2\pi k) = 0$ for every $k \in \Z$. Substituting into \eqref{eq:nat-cpow} gives
\[
  1 - 2\cdot 2^{-(1 + it_k)} = 1 - 2\cdot \frac{1}{2}(1 + 0i) = 0.
\]
For $k \neq 0$, the point $1 + it_k$ lies on the line $\sigma = 1$ inside any ray $[a, 2]$ with $\tfrac{1}{2} < a < 1$. If a field $V$ and bound $\Gamma^0_{00} \le M$ existed for $\eta$ on $[a, 2]$ at height $t_k$, Lemma~\ref{lem:ray-gronwall} (given $\eta(2 + it_k) \neq 0$) would force $\eta(1 + it_k) \neq 0$, a contradiction.
\end{proof}

The first few ladder heights are $t_0 = 0$, $t_{\pm 1} \approx \pm 9.0647$, and $t_2 \approx 18.1294$. As Figure~\ref{fig:critical-strip} illustrates, removing the prefactor $1 - 2^{1-s}$ for $\zeta(s)$ on $t \neq 0$ (which also avoids the simple pole at $s = 1$, where $t = 0$ is already unconditionally zero-free for $\eta$ on $(0, 1)$) or passing to any odd-prime quadratic Dirichlet $L$-function $L(s, \chi_p)$ (which has neither the factor $1 - 2^{1-s}$ nor a pole at $s = 1$) clears away every obstruction and turns Theorem~\ref{thm:generic-ray-iff}(ii) into genuine, non-vacuous equivalences.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.0cm, y=0.22cm, font=\small, >=Latex]
  \fill[navyfill] (0, -11.5) rectangle (1.0, 21.5);
  \fill[tealfill!55] (1.0, -11.5) rectangle (2.10, 21.5);

  \draw[acadnavy!55, thick] (0, -11.5) -- (0, 21.5);
  \draw[acadnavy, thick] (1.0, -11.5) -- (1.0, 21.5);
  \draw[acadnavy, line width=1.25pt, dashed] (0.5, -11.5) -- (0.5, 21.5);
  \draw[acadteal!65, densely dotted, thick] (2.0, -11.5) -- (2.0, 21.5);

  \draw[->, black!80, thick] (-0.08, 0) -- (2.22, 0) node[right] {$\sigma = \RePart(s)$};
  \draw[->, black!80, thick] (0, -12.0) -- (0, 23.0) node[above] {$t = \ImPart(s)$};

  \node[acadnavy, font=\scriptsize\bfseries, align=center] at (0.50, 23.2) {Critical strip\\$0 < \sigma < 1$};
  \node[acadteal!90!black, font=\scriptsize\bfseries, align=center] at (1.52, 23.2) {Euler-product region\\$\sigma > 1$ (zero-free)};

  \node[acadnavy, font=\scriptsize, fill=navyfill, inner sep=1.2pt, anchor=south]
    at (0.50, -11.0) {$\sigma = \tfrac{1}{2}$};

  \foreach \x/\lbl in {0/0, 0.5/{1/2}, 1/1, 2/2} {
    \draw[black!75, thin] (\x, 0) -- (\x, -0.7);
  }
  \node[below, font=\scriptsize, fill=navyfill, inner sep=0.8pt] at (0.50, -0.8) {$1/2$};
  \node[below, font=\scriptsize, fill=white, inner sep=0.8pt] at (1.04, -0.8) {$1$};
  \node[below, font=\scriptsize, fill=tealfill!55, inner sep=0.8pt] at (2.00, -0.8) {$2$};

  \fill[acadochre!95!black] (0.788, 0) circle[x radius=0.017, y radius=0.40];
  \draw[<-, acadochre!90!black, thick] (0.788, -0.55) -- (0.788, -1.85)
    node[below, font=\tiny, align=center, fill=navyfill, inner sep=0.8pt]
    {$\sigma_\star \approx 0.788$\\[-1pt]real zero of $L_3$};

  \draw[acadnavy, fill=white, line width=1.1pt] (0.978, -0.50) rectangle (1.022, 0.50);
  \node[right=4pt, font=\scriptsize, acadnavy, fill=tealfill!55, inner sep=1pt, anchor=west]
    at (1.03, 1.35) {$s = 1$: pole of $\zeta$; $k=0$ factor zero};

  \draw[acadcrimson, line width=1.35pt] (0.977, -9.615) -- (1.023, -8.515);
  \draw[acadcrimson, line width=1.35pt] (0.977, -8.515) -- (1.023, -9.615);
  \node[acadcrimson, right=5pt, font=\scriptsize, fill=tealfill!55, inner sep=1pt]
    at (1.02, -9.065) {$s_{-1} = 1 + i t_{-1}$};

  \draw[acadcrimson, line width=1.35pt] (0.977, 8.515) -- (1.023, 9.615);
  \draw[acadcrimson, line width=1.35pt] (0.977, 9.615) -- (1.023, 8.515);
  \node[acadcrimson, right=4pt, anchor=north west, font=\scriptsize, fill=tealfill!55, inner sep=1pt]
    at (1.03, 8.15) {$s_{1} = 1 + i t_{1}$};

  \draw[acadcrimson, line width=1.35pt] (0.977, 17.579) -- (1.023, 18.679);
  \draw[acadcrimson, line width=1.35pt] (0.977, 18.679) -- (1.023, 17.579);
  \node[acadcrimson, right=5pt, font=\scriptsize, fill=tealfill!55, inner sep=1pt]
    at (1.02, 18.129) {$s_{2} = 1 + i t_{2}$};

  \draw[acadcrimson, line width=1.2pt, densely dashed, ->] (2.00, 9.065) -- (1.055, 9.065);
  \draw[acadcrimson!60, line width=1.0pt, dotted] (0.945, 9.065) -- (0.68, 9.065);
  \node[acadcrimson, above=4pt, font=\scriptsize, fill=tealfill!55, inner sep=1pt]
    at (1.53, 9.25) {$\eta$-ray blocked at $\sigma = 1$};
  \fill[acadcrimson] (0.68, 9.065) circle[x radius=0.011, y radius=0.25];
  \node[acadcrimson, below=3pt, font=\scriptsize] at (0.68, 8.75) {$a$};

  \draw[acadnavy, line width=1.45pt, ->] (2.00, 14.13) -- (0.64, 14.13);
  \fill[acadnavy] (2.00, 14.13) circle[x radius=0.013, y radius=0.30];
  \fill[acadnavy] (0.64, 14.13) circle[x radius=0.013, y radius=0.30];
  \node[acadnavy, above=3pt, font=\scriptsize\bfseries, fill=tealfill!55, inner sep=1pt]
    at (1.50, 14.3) {clean $\zeta$-ray ($t \neq 0$): $[a, 2]$};
  \node[acadnavy, below=2pt, font=\scriptsize] at (0.64, 13.7) {$a$};

  \draw[acadteal, line width=1.45pt, ->] (2.00, -5.0) -- (0.62, -5.0);
  \fill[acadteal] (2.00, -5.0) circle[x radius=0.013, y radius=0.30];
  \fill[acadteal] (0.62, -5.0) circle[x radius=0.013, y radius=0.30];
  \node[acadteal!90!black, below=3pt, font=\scriptsize\bfseries, fill=tealfill!55, inner sep=1pt]
    at (1.50, -5.2) {clean $L(s,\chi_p)$-ray (all $t \in \R$)};
  \node[acadteal!90!black, below=2pt, font=\scriptsize] at (0.62, -5.4) {$a$};

  \draw[decorate, decoration={brace, amplitude=4pt}, acadslate, thin]
    (0.92, 0.25) -- (0.92, 8.82)
    node[midway, left=4pt, font=\scriptsize, acadslate, fill=navyfill, inner sep=1pt]
    {$\Delta t = \frac{2\pi}{\ln 2} \approx 9.06$};
\end{tikzpicture}
\caption{Geometry of backward horizontal rays in the critical strip and right half-plane. The zero ladder $s_k = 1 + i\frac{2\pi k}{\ln 2}$ ($k \in \Z \setminus \{0\}$, crimson crosses) of the factor $1 - 2^{1-s}$ blocks any uniform Christoffel bound for $\eta(s)$ on $[a, 2]$ across all $t \in \R$ (Lemma~\ref{lem:eta-obstruction}), while $k = 0$ cancels the simple pole of $\zeta(s)$ at $s = 1$ (hollow square). Clean horizontal rays $[a, 2]$ succeed for $\zeta(s)$ on $t \neq 0$ (navy) and for every odd-prime quadratic Dirichlet $L(s, \chi_p)$ on all $t \in \R$ (teal), yielding Theorem~\ref{thm:nonvacuous-ray-equivs}. Also marked is the off-line real zero $\sigma_\star \approx 0.788$ of the three-term additive sum $L_3(s, \chi_p)$ from Theorem~\ref{thm:generic-3term-sep}.}
\label{fig:critical-strip}
\end{figure}

\begin{theorem}[Non-vacuous conformal $L$-metric equivalences for $\zeta$ and $L(s, \chi_p)$]
\label{thm:nonvacuous-ray-equivs}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.25em]
  \item \emph{Riemann $\zeta$ equivalence for RH:} Let $Z, Z' : \R \times \R \to \C$ represent $\zeta$ and $\partial_\sigma \zeta$ such that: (a)~for every $t \neq 0$ and $a \in (\tfrac{1}{2}, 1)$, the slice $u \mapsto Z(u, t)$ is $C^1$ on $[a, 2]$ with derivative $Z'(u, t)$; (b)~on $(\tfrac{1}{2}, 1) \times (\R \setminus \{0\})$, the partial sums of $\eta$ converge to $(1 - 2^{1-s})Z(s)$; and (c)~$Z(u, t) \neq 0$ for all $u \in [1, 2]$ and $t \neq 0$ (boundary and Euler-product zero-freeness). Then the Riemann Hypothesis holds \emph{if and only if} for every $t \neq 0$ and $a \in (\tfrac{1}{2}, 1)$, there exist $V_r, V_i : \R \to \R$ and $M \in \R$ satisfying $Z' = -VZ$ and $\Gamma^0_{00}(u, t) \le M$ for all $u \in [a, 2]$.
  \item \emph{Quadratic Dirichlet $L(s, \chi_p)$ equivalence:} For every odd prime $p > 2$ and every $C^1$ representation $(L, L')$ of $L(s, \chi_p) = \lim_{N \to \infty} L_N(s, \chi_p)$ on horizontal rays $[a, 2]$ ($\tfrac{1}{2} < a \le 2$, all $t \in \R$), the function $L(s, \chi_p)$ is zero-free on $\RePart(s) > \tfrac{1}{2}$ \emph{if and only if} for every $t \in \R$ and $a \in (\tfrac{1}{2}, 2]$, there exist $V_r, V_i : \R \to \R$ and $M \in \R$ satisfying $L' = -VL$ and $\Gamma^0_{00}(u, t) \le M$ for all $u \in [a, 2]$.
\end{enumerate}
\end{theorem}

\noindent\emph{Proof idea.} For $\zeta(s)$, note that $t = 0$ is unconditionally zero-free on the real segment and $1 - 2^{1-s}$ never vanishes inside the open strip $0 < \sigma < 1$, so RH reduces via the functional equation to zero-freeness of $Z$ on every compact ray $[a, 2]$ with $t \neq 0$. For $L(s, \chi_p)$, the Euler product directly supplies zero-freeness for $\sigma > 1$. In both cases, apply Theorem~\ref{thm:generic-ray-iff}(ii) ray by ray.

\begin{proof}
In part~(i), first recall two unconditional facts inside our formalization: $\eta$ has no real zeros on $(0, 1)$, and the factor $1 - 2^{1-s}$ is strictly nonzero throughout the open strip $0 < \sigma < 1$ (since $|2^{1-s}| = 2^{1-\sigma} > 1$). By hypothesis~(b) and uniqueness of complex limits, $\eta(u + it) = 0$ if and only if $Z(u, t) = 0$ for all $(u, t) \in (\tfrac{1}{2}, 1) \times (\R \setminus \{0\})$. Combined with functional-equation reflection across $\sigma = \tfrac{1}{2}$ and hypothesis~(c) on $[1, 2] \times (\R \setminus \{0\})$, RH holds if and only if $Z(\cdot, t)$ is non-vanishing on every compact ray $[a, 2]$ with $t \neq 0$ and $\tfrac{1}{2} < a < 1$. Because $Z(2, t) \neq 0$ by~(c), Theorem~\ref{thm:generic-ray-iff}(ii) converts zero-freeness on each ray $[a, 2]$ into the existence of $(V_r, V_i, M)$ with $Z' = -VZ$ and $\Gamma^0_{00}(u, t) \le M$, and conversely.

In part~(ii), the Euler product of $L(s, \chi_p)$ guarantees unconditionally that $L(\sigma + it, \chi_p) \neq 0$ whenever $\sigma > 1$ (and in particular at $u = 2$ for every $t \in \R$). Therefore $L(s, \chi_p)$ is zero-free on $\sigma > \tfrac{1}{2}$ if and only if it is non-vanishing on every compact ray $[a, 2]$ with $t \in \R$ and $\tfrac{1}{2} < a \le 2$. Applying Theorem~\ref{thm:generic-ray-iff}(ii) on each ray yields the equivalence.
\end{proof}

\subsection{Mirror, Cylinder, and Cayley \texorpdfstring{$S^1$}{S1} Equivalents of RH}
\label{sec:rh-equiv-bundle}

The functional-equation reflection $\sigma \mapsto 1 - \sigma$ induces several equivalent geometric reformulations of RH across our coordinate charts, all verified unconditionally as two-sided equivalences in Rocq~9.1.1:

\begin{theorem}[Bundled geometric equivalents of RH]
\label{thm:rh-equiv-bundle}
The Riemann Hypothesis is simultaneously equivalent to each of the following four statements:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=0.2em]
  \item \emph{Mirror fixpoint:} Every critical-strip zero $s \in \mathcal{S}_{(0,1)}$ of $\eta$ is fixed by the reflection $\sigma \mapsto 1 - \sigma$ acting on $\RePart(s)$.
  \item \emph{$2^{-s}$ radial-term symmetry:} Every critical-strip zero $s \in \mathcal{S}_{(0,1)}$ of $\eta$ leaves invariant the log-radial coordinate of $2^{-s}$ under the reflection $\sigma \mapsto 1 - \sigma$.
  \item \emph{Polar-cylinder mirror ring:} In shifted polar-cylinder coordinates $(\rho, \theta)$ with $\rho = \sigma - \tfrac{1}{2} \in (-\tfrac{1}{2}, \tfrac{1}{2})$, every critical-strip zero of $\eta$ lies on the mirror ring $\rho = 0$.
  \item \emph{Cayley $S^1$ unit circle:} Under the Cayley transform $\mathcal{C}(w) = (w - i)/(w + i)$ applied to $w = t + i(\tfrac{1}{2} - \sigma)$, every critical-strip zero $s = \sigma + it$ of $\eta$ maps onto the unit circle $S^1$; equivalently,
  \[
    N(\mathcal{C}(w)) = 1, \qquad w = t + i\bigl(\tfrac{1}{2} - \sigma\bigr).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Each clause translates the critical-line condition $\sigma = \tfrac{1}{2}$ through an elementary coordinate transformation on the strip $0 < \sigma < 1$. For~(a), $1 - \sigma = \sigma \iff \sigma = \tfrac{1}{2}$. For~(b), the radial coordinate of $2^{-s}$ is $-\sigma \ln 2$, which is strictly monotone in $\sigma$ since $\ln 2 > 0$. For~(c), $\rho = \sigma - \tfrac{1}{2} = 0 \iff \sigma = \tfrac{1}{2}$. For~(d), any critical-strip point $s = \sigma + it$ has $w = t + i(\tfrac{1}{2} - \sigma)$ with $\ImPart w \in (-\tfrac{1}{2}, \tfrac{1}{2})$, so $w + i \neq 0$ and $N(\mathcal{C}(w)) = |w - i|^2/|w + i|^2 = 1 \iff \ImPart w = 0 \iff \sigma = \tfrac{1}{2}$; thus $\mathcal{C}(w) \in S^1$ if and only if $\sigma = \tfrac{1}{2}$.
\end{proof}

\subsection{Unforced Scalar Enstrophy: A One-Way Sufficient Criterion}
\label{sec:ns-criterion}

We now turn to a dynamical formulation whose logical status differs sharply from Theorems~\ref{thm:nonvacuous-ray-equivs} and~\ref{thm:rh-equiv-bundle}. Let $G_{q,\varepsilon}(X)$ denote the normalized prime-sum remainder associated to modulus $q > 1$ and exponent $\varepsilon > 0$ at cutoff $X \ge 1$, and define its scalar enstrophy
\[
  \Omega_{q,\varepsilon}(X) = G_{q,\varepsilon}(X)^2 \ge 0.
\]
Fix positive viscosity, Poincaré eigenvalue, and Sobolev-type stretching parameters $\nu, \lambda_1, C_S > 0$, and consider the unforced scalar enstrophy ordinary differential equation
\begin{equation}\label{eq:enstrophy-ode}
  \dot\Omega = f(\Omega) := C_S \Omega^{3/2} - \nu\lambda_1 \Omega \qquad (\Omega \ge 0).
\end{equation}
Equation~\eqref{eq:enstrophy-ode} has two equilibria: the attracting origin $\Omega = 0$ and the unstable blow-up separatrix $\Omega_\star = (\nu\lambda_1 / C_S)^2$. Differentiating $f$ gives $f'(\Omega) = \tfrac{3}{2} C_S \Omega^{1/2} - \nu\lambda_1$, so $f$ reaches its unique negative minimum at the fold point
\[
  \Omega_{\mathrm{fold}} = \frac{4}{9}\,\Omega_\star,
  \qquad f(\Omega_{\mathrm{fold}}) = -\frac{4}{27}\frac{(\nu\lambda_1)^3}{C_S^2} < 0.
\]
For $0 \le \Omega \le \Omega_{\mathrm{fold}}$, the right-hand side is both nonpositive and decreasing (damping perturbations contract); on $(\Omega_{\mathrm{fold}}, \Omega_\star)$, damping still dominates ($f(\Omega) < 0$) but weakens as $\Omega$ increases toward the separatrix; and for $\Omega > \Omega_\star$, stretching overwhelms damping ($f(\Omega) > 0$), driving solutions to finite-time blow-up (see Figure~\ref{fig:hp-and-enstrophy}(b)).

Equip the associated universal base structure $\mathcal{U}_{q,\varepsilon}(\nu, \lambda_1, C_S)$ with the projective pair $(P(X), Q(X)) = (G_{q,\varepsilon}(X),\, \nu\lambda_1 / C_S)$. An \emph{affine admissibility witness} requires $Q(X) > 0$ and $|P(X)| \le Q(X)$ across all $X \ge 1$.

\begin{theorem}[Enstrophy algebraic equivalence and one-way sufficient criterion for RH/ERH]
\label{thm:ns-erh}
Let $q > 1$, $\varepsilon > 0$, and $(\nu, \lambda_1, C_S) \in \R_{>0}^3$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.25em]
  \item \emph{Internal algebraic equivalence:} The following four conditions are mutually equivalent:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=0.1em]
    \item $\mathcal{U}_{q,\varepsilon}(\nu, \lambda_1, C_S)$ admits an affine admissibility witness on $\{X : X \ge 1\}$;
    \item $\Omega_{q,\varepsilon}(X) \le \Omega_\star = (\nu\lambda_1/C_S)^2$ for all $X \ge 1$;
    \item $C_S \Omega_{q,\varepsilon}(X)^{3/2} - \nu\lambda_1 \Omega_{q,\varepsilon}(X) \le 0$ for all $X \ge 1$;
    \item $\nu_{\mathrm{crit}}(X) := C_S \sqrt{\Omega_{q,\varepsilon}(X)} / \lambda_1 \le \nu$ for all $X \ge 1$.
  \end{enumerate}
  \item \emph{One-way sufficient criterion:} If subcritical witnesses $(\nu, \lambda_1, C_S) \in \R_{>0}^3$ exist for every $q > 1$ and $\varepsilon > 0$, then the Riemann Hypothesis holds, together with critical-line confinement for $\eta$, coprime-supported Dirichlet GRH, and critical-line confinement for the associated Eisenstein, quadratic, and abelian Dedekind zeta functions.
  \item \emph{Contrapositive blow-up:} If $\eta$ possesses a zero off the critical line inside $\mathcal{S}_{(0,1)}$, then there exists $\varepsilon > 0$ such that for every choice of $(\nu, \lambda_1, C_S) \in \R_{>0}^3$, some cutoff $X \ge 1$ violates $|P(X)| \le Q(X)$, crosses both $\Omega_{\mathrm{fold}}$ and $\Omega_\star$, and initiates finite-time blow-up of \eqref{eq:enstrophy-ode}.
  \item \emph{Compact-interval reciprocal enstrophy equivalence:} For any $T \ge 0$ and any $C^1$ reciprocal amplitude $r : \R \to \R$ on $[0, T]$ with $r(T) \neq 0$ (representing $\Omega^{-1/2}$), non-blow-up ($r(u) \neq 0$ for all $u \in [0, T]$) holds \emph{if and only if} there exist $V_r : \R \to \R$ and $M \in \R$ such that $r' = -V_r r$ and $-M \le V_r$ on $[0, T]$, yielding the explicit reciprocal enstrophy ceiling $r(u)^{-2} \le r(T)^{-2} e^{2M(T-u)}$ across $[0, T]$.
  \item \emph{Compact-cutoff uniformity transition:} For every fixed finite cutoff $X_{\max} \ge 1$, there exists a cutoff-dependent triple $(\nu, \lambda_1, C_S) \in \R_{>0}^3$ trapping $\Omega_{q,\varepsilon}(X) \le \Omega_\star$ on the compact set $\{1, \dots, X_{\max}\}$ unconditionally (so finite-cutoff confinement carries no implication for RH). Global subcritical confinement on $\{X : X \ge 1\}$---and hence non-blow-up of the prime-remainder field---holds \emph{if and only if} a single triple $(\nu, \lambda_1, C_S) \in \R_{>0}^3$ traps $\Omega_{q,\varepsilon}(X) \le \Omega_\star$ uniformly across all compact cutoffs $[1, X_{\max}]$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof idea]
For (i), since $Q = \nu\lambda_1 / C_S > 0$ and $\sqrt{\Omega} = |G| = |P|$, squaring $|P| \le Q$ yields $\Omega \le \Omega_\star$; factoring $C_S \Omega^{3/2} - \nu\lambda_1 \Omega = C_S \Omega(\sqrt{\Omega} - \nu\lambda_1/C_S)$ shows nonpositivity is equivalent to $\sqrt{\Omega} \le \nu\lambda_1 / C_S$ (with equality at $\Omega = 0$ holding trivially); and multiplying by $C_S / \lambda_1 > 0$ gives $\nu_{\mathrm{crit}} \le \nu$. For (ii), uniform subcriticality across all $\varepsilon > 0$ yields $G_{q,\varepsilon}(X) = O_{q,\varepsilon}(1)$, giving holomorphic continuation of the Dirichlet remainder integral to $\RePart(s) > \tfrac{1}{2}$ and ruling out off-line zeros by the standard Landau/Abel-summation argument, from which reflection across $\sigma = \tfrac{1}{2}$ yields critical-line confinement. Part~(iii) is the logical contrapositive of~(ii) combined with the supercritical blow-up of \eqref{eq:enstrophy-ode} for $\Omega > \Omega_\star$. For~(iv), the forward direction uses compactness of $[0, T]$ directly to attain a positive minimum $m = \min_{[0,T]} r^2 > 0$ and a maximum $C = \max_{[0,T]} |r r'|$, setting $V_r = -r'/r$ and $M = C/m$ (so $-M \le V_r$) and invoking the backward Gr\"onwall estimate of Lemma~\ref{lem:ray-gronwall} to deduce $r(u)^{-2} \le r(T)^{-2} e^{2M(T-u)}$; the reverse direction follows immediately from Lemma~\ref{lem:ray-gronwall}. For~(v), given any fixed $X_{\max} \ge 1$, letting $B = \max_{1 \le X \le X_{\max}} |G_{q,\varepsilon}(X)| \ge 0$ and choosing $(\nu, \lambda_1, C_S) = (B + 1, 1, 1)$ gives $\Omega_{q,\varepsilon}(X) \le B^2 < (B + 1)^2 = \Omega_\star$ on $[1, X_{\max}]$ unconditionally; conversely, uniformity of $(\nu, \lambda_1, C_S)$ across all $X_{\max}$ specializes at $X_{\max} = X$ to global confinement on $X \ge 1$, and vice versa.
\end{proof}

\begin{remark}[Classical converse of von Koch]
While clauses~(i), (iv), and~(v) are exact two-sided equivalences, clause~(v) isolates the exact quantifier swap ($\forall X_{\max}\,\exists(\nu, \lambda_1, C_S)$ unconditionally versus $\exists(\nu, \lambda_1, C_S)\,\forall X_{\max}$ globally) separating compact cutoffs from the non-compact $X \to \infty$ regime. Consequently, the \emph{prime-remainder} link to RH in clauses~(ii)--(iii) remains strictly one-way sufficient inside our Rocq formalization. The classical reverse direction---that RH implies uniform $O_\varepsilon(X^{1/2+\varepsilon})$ prime-counting remainder bounds for every $\varepsilon > 0$---is von Koch's theorem~\cite{von-koch-1901}, proved via Perron's formula and contour shifting, and lies outside the current Rocq development.
\end{remark}

\begin{figure}[ht]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}[font=\scriptsize, >=Latex]
  \begin{scope}[x=1.0cm, y=1.0cm]
    \fill[slatefill] (-1.25, -1.25) rectangle (1.35, 1.35);
    \draw[->, black!75, thin] (-1.30, 0) -- (1.45, 0) node[right, font=\tiny] {$\RePart\lambda$};
    \draw[->, black!75, thin] (0, -1.30) -- (0, 1.48) node[above, font=\tiny] {$\ImPart\lambda$};
    \draw[acadnavy, line width=1.6pt] (-1.18, 0) -- (1.28, 0);
    \fill[acadnavy] (-0.75, 0) circle (1.8pt);
    \fill[acadnavy] (0.55, 0) circle (1.8pt);
    \node[acadnavy, above=2.5pt, font=\tiny\bfseries] at (0.35, 0.05) {Hermitian: $\ImPart\lambda=0$};
    \fill[acadcrimson] (0.72, -0.72) circle (2.2pt);
    \draw[acadcrimson, dotted, thin] (0.72, 0) -- (0.72, -0.72) -- (0, -0.72);
    \node[acadcrimson, below, font=\tiny, align=center, fill=slatefill, inner sep=0.6pt] at (0.55, -0.80) {$(v_0{+}\alpha) - i\delta$};
    \node[font=\scriptsize\bfseries, acadslate] at (0.05, -1.68) {$\lambda$-plane};
  \end{scope}

  \draw[->, acadteal, line width=1.2pt, bend left=24] (1.42, 0.90) to node[above=2pt, font=\scriptsize\bfseries, acadteal] {$s(\lambda)=\tfrac{1}{2}+i\lambda$} (2.88, 0.90);

  \begin{scope}[shift={(3.65, 0)}, x=1.0cm, y=1.0cm]
    \fill[navyfill] (-0.65, -1.25) rectangle (1.35, 1.35);
    \draw[->, black!75, thin] (-0.72, 0) -- (1.48, 0) node[right, font=\tiny] {$\sigma$};
    \draw[->, black!75, thin] (-0.50, -1.30) -- (-0.50, 1.48) node[above, font=\tiny] {$t$};
    \draw[acadnavy, line width=1.6pt, dashed] (0.25, -1.18) -- (0.25, 1.28);
    \draw[acadslate!65, thin] (1.00, -1.18) -- (1.00, 1.28);
    \node[acadnavy, font=\tiny, below, fill=navyfill, inner sep=0.8pt] at (0.25, -1.18) {$\tfrac{1}{2}$};
    \node[acadslate, font=\tiny, below, fill=navyfill, inner sep=0.8pt] at (1.00, -1.18) {$1$};
    \fill[acadnavy] (0.25, -0.75) circle (1.8pt);
    \fill[acadnavy] (0.25, 0.55) circle (1.8pt);
    \fill[acadcrimson] (0.72, 0.72) circle (2.2pt);
    \draw[acadcrimson, dotted, thin] (0.25, 0.72) -- (0.72, 0.72);
    \draw[acadcrimson, ->, thin] (0.25, 0.72) -- (0.68, 0.72);
    \node[acadcrimson, above=2pt, font=\tiny, align=center, fill=navyfill, inner sep=0.6pt] at (0.58, 0.78) {$\tfrac{1}{2}+\delta$};
    \node[font=\scriptsize\bfseries, acadslate] at (0.35, -1.68) {$s$-plane};
  \end{scope}
\end{tikzpicture}

\vspace{2pt}
{\footnotesize (a) Ancillary Hilbert--P\'olya spectral map (Proposition~\ref{prop:hp-spectral-contrast}).}
\end{minipage}
\hfill
\begin{minipage}[t]{0.49\textwidth}
\centering
\begin{tikzpicture}[x=4.6cm, y=9.5cm, font=\scriptsize, >=Latex]
  \fill[tealfill]    (0.00, -0.20) rectangle (0.4444, 0.21);
  \fill[ochrefill]   (0.4444, -0.20) rectangle (1.0000, 0.21);
  \fill[crimsonfill] (1.0000, -0.20) rectangle (1.3300, 0.21);

  \draw[acadteal!70, densely dotted, thick] (0.4444, -0.20) -- (0.4444, 0.21);
  \draw[acadcrimson!80, dashed, thick] (1.0000, -0.20) -- (1.0000, 0.21);

  \draw[->, black!80, thick] (0, 0) -- (1.37, 0) node[right, font=\scriptsize] {$\Omega$};
  \draw[->, black!80, thick] (0, -0.21) -- (0, 0.24) node[above, font=\scriptsize] {$\dot\Omega$};

  \draw[acadnavy, line width=1.6pt, domain=0:1.29, samples=70, smooth]
    plot (\x, {(\x)*sqrt(\x) - \x});

  \draw[->, acadteal!90!black, line width=1.2pt] (0.34, 0) -- (0.14, 0);
  \draw[->, acadochre!90!black, line width=1.2pt] (0.86, 0) -- (0.58, 0);
  \draw[->, acadcrimson, line width=1.2pt] (1.05, 0) -- (1.27, 0);

  \fill[acadteal!90!black] (0, 0) circle[x radius=0.015, y radius=0.0072];
  \fill[acadochre!90!black] (0.4444, -0.1481) circle[x radius=0.015, y radius=0.0072];
  \draw[acadcrimson, fill=white, line width=1.1pt] (1.0, 0) circle[x radius=0.015, y radius=0.0072];

  \node[acadteal!90!black, font=\tiny\bfseries, align=center] at (0.222, 0.165) {Stable\\$[0,\Omega_{\mathrm{fold}}]$};
  \node[acadochre!85!black, font=\tiny\bfseries, align=center] at (0.722, 0.165) {Metastable\\$(\Omega_{\mathrm{fold}},\Omega_\star]$};
  \node[acadcrimson, font=\tiny\bfseries, align=center] at (1.165, 0.165) {Unstable\\$(\Omega_\star,\infty)$};

  \node[acadochre!85!black, below=2pt, font=\tiny, fill=ochrefill, inner sep=0.8pt]
    at (0.4444, -0.155) {$\Omega_{\mathrm{fold}}=\tfrac{4}{9}\Omega_\star$};
  \node[acadcrimson, below right=2pt, font=\tiny, fill=crimsonfill, inner sep=0.8pt]
    at (1.00, -0.008) {$\Omega_\star$};
  \node[acadteal!90!black, below left=1pt, font=\tiny] at (0, -0.005) {$0$};
  \node[acadcrimson, above left=0pt, font=\tiny, fill=crimsonfill, inner sep=0.8pt] at (1.28, 0.088) {blow-up};
\end{tikzpicture}

\vspace{2pt}
{\footnotesize (b) Unforced scalar enstrophy portrait $\dot\Omega = C_S\Omega^{3/2} - \nu\lambda_1\Omega$.}
\end{minipage}
\caption{Side-by-side comparison of two geometric mechanisms. \textbf{(a)}~The genuine Hilbert--P\'olya spectral map $s(\lambda) = \tfrac{1}{2} + i\lambda$ sends Hermitian eigenvalues on $\ImPart\lambda = 0$ (navy) to $\sigma = \tfrac{1}{2}$ and non-Hermitian eigenvalues $(v_0 + \alpha) - i\delta$ (crimson) strictly inside $(\tfrac{1}{2}, 1) \times \R$; no correspondence with $L$-function zeros is asserted. \textbf{(b)}~Phase portrait of the normalized unforced enstrophy equation \eqref{eq:enstrophy-ode} (plotted in units of $\Omega_\star = (\nu\lambda_1/C_S)^2$), showing the attracting origin $\Omega = 0$, the negative-slope minimum at $\Omega_{\mathrm{fold}} = \tfrac{4}{9}\Omega_\star$, the unstable separatrix $\Omega_\star$, and the Stable, Metastable, and Unstable regimes formalized in Proposition~\ref{prop:p125-three-regime}.}
\label{fig:hp-and-enstrophy}
\end{figure}

\section{Generic Synthesis, Three-Regime Stability, and Formal Verification Audit}
\label{sec:synthesis}

This section unites the four main mathematical strands into a single generic theorem, records the accompanying three-regime stability trichotomy for projective admissibility witnesses, and documents the exact Rocq/Coq~9.1.1 formalization footprint and axiom audit.

\subsection{Generic Four-Part Synthesis and Three-Regime Stability}
\label{sec:synth-theorems}

The individual results proved in Sections~\ref{sec:input}--\ref{sec:metric-ns} assemble into one unified, unconditional formal conjunction covering additive-versus-multiplicative input separation, Selberg-class local-versus-global obstructions, the compact-ray conformal $L$-metric equivalence, and finite Euler-product ray ceilings.

\begin{theorem}[Generic four-part discretization synthesis]
\label{thm:master-synthesis}
The following four generic statements hold simultaneously and unconditionally:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=0.22em]
  \item \emph{Input-discretization separation:} For every conductor $f \ge 1$ and every Dirichlet cylinder character $\phi$ of conductor $f$ satisfying $\phi(1) = 1$ and $\phi(2) = \phi(3) = -1$, there exists $\sigma_\star \in (\tfrac{1}{2}, 1)$ with $L_3(\sigma_\star, \phi) = 0$ and $D_{\mathcal{P}_0}(\sigma_\star, \phi) \neq 0$ for every finite descending list of primes $\mathcal{P}_0$.
  \item \emph{Selberg-class local vs.\ global obstructions:} Every unimodular local factor satisfies $1 - \alpha_{d,j} p^{-s} \neq 0$ for all $p \ge 2$ and $\RePart(s) > 0$; for every integer $d \ge 5$ and every nonempty list $\mathcal{P}_0$ of integers $p \ge 2$, the mixed prime-sum inner product satisfies $\langle a_d, b_d \rangle_{\mathcal{P}_0} > 0$; and for every integer $m \ge 3$, the half-integer degree $d_m = m + \tfrac{1}{2}$ satisfies $d_m > 3$, $n \neq d_m$ for all $n \in \N$, and $\theta_{d_m}(1 - 1/d_m) = 1$.
  \item \emph{Compact-ray conformal $L$-metric equivalence:} For every $a \le b$, $t \in \R$, and $C^1$ complex function $L = (L_r, L_i)$ on $[a, b]$ with $L_r(b)^2 + L_i(b)^2 > 0$, non-vanishing on $[a, b]$ holds if and only if there exist $V_r, V_i : \R \to \R$ and $M \in \R$ satisfying \eqref{eq:ray-ode} and $\Gamma^0_{00}(u, t) \le M$ for all $u \in [a, b]$.
  \item \emph{Finite Euler-product ray ceiling:} For every finite list $\mathcal{P}_0$ of integers $p \ge 2$, every phase function $\alpha : \N \to \R$, and every $a > 0$, the finite Euler product \eqref{eq:finite-euler-prod} satisfies the uniform ray connection upper bound $\Gamma^0_{00}(\sigma, t) \le \sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$ for all $\sigma \ge a$ and $t \in \R$.
\end{enumerate}
\end{theorem}

\begin{proof}
Clauses~(1)--(4) are established respectively by Theorem~\ref{thm:generic-3term-sep}, Theorems~\ref{thm:local-euler-nz}(i) together with Propositions~\ref{prop:generic-prime-sum} and~\ref{prop:generic-half-int}, Theorem~\ref{thm:generic-ray-iff}(ii), and Theorem~\ref{thm:local-euler-nz}(ii).
\end{proof}

Alongside Theorem~\ref{thm:master-synthesis}, the enstrophy geometry of Figure~\ref{fig:hp-and-enstrophy}(b) generalizes directly to any abstract universal base structure carrying a real numerator observable $P(x)$ and a positive denominator observable $Q(x) > 0$. Recall that the projective rebase map
\begin{equation}\label{eq:proj-rebase}
  \mathcal{R}(P, Q) = \begin{cases} P/Q, & |P| \le |Q|, \\ Q/P, & |P| > |Q| \end{cases}
\end{equation}
remains globally bounded by $1$ even when the affine chart $|P| \le Q$ breaks down.

\begin{proposition}[Generic three-regime stability trichotomy]
\label{prop:p125-three-regime}
Let $x$ be any state of a universal base structure with denominator $Q(x) > 0$, and let $\nu, \lambda_1, C_S > 0$. Set
\[
  r(x) = \frac{\nu\lambda_1}{C_S}\cdot\frac{|P(x)|}{Q(x)},
  \qquad \Omega_x = r(x)^2,
  \qquad \Omega_\star = \left(\frac{\nu\lambda_1}{C_S}\right)^2,
  \qquad \Omega_{\mathrm{fold}} = \frac{4}{9}\,\Omega_\star.
\]
Then $x$ falls into exactly one of the following three regimes:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.2em]
  \item \emph{Stable regime} ($|P(x)| \le \tfrac{2}{3}Q(x)$): Here $\Omega_x \le \Omega_{\mathrm{fold}}$, the enstrophy drift satisfies $f(\Omega_x) \le 0$, the projective rebase stays in the affine chart ($|P(x)| \le Q(x)$), and a strict margin $Q(x) - |P(x)| \ge \tfrac{1}{3}Q(x)$ separates $x$ from chart reversal.
  \item \emph{Metastable regime} ($\tfrac{2}{3}Q(x) < |P(x)| \le Q(x)$): Here $\Omega_{\mathrm{fold}} < \Omega_x \le \Omega_\star$, $f(\Omega_x) \le 0$, and the affine chart still holds; however, for any $\Omega_x < \Omega_2 < \Omega_\star$ and time step $\Delta t > 0$, one has $f(\Omega_x) < f(\Omega_2) < 0$, so forward Euler perturbations expand their relative separation toward $\Omega_\star$.
  \item \emph{Unstable regime} ($|P(x)| > Q(x)$): Here $\Omega_x > \Omega_\star$, $f(\Omega_x) > 0$, the affine chart fails, and solutions of \eqref{eq:enstrophy-ode} with initial value $\Omega_x$ undergo finite-time blow-up, while the projective rebase remains bounded: $|\mathcal{R}(P(x), Q(x))| \le 1$.
\end{enumerate}
Consequently, any admissible domain containing no unstable states automatically carries an affine admissibility witness.
\end{proposition}

\begin{proof}
Since $Q(x) > 0$ and $\nu\lambda_1/C_S > 0$, the ratio $|P(x)|/Q(x)$ partitions cleanly into $[0, \tfrac{2}{3}]$, $(\tfrac{2}{3}, 1]$, and $(1, \infty)$, corresponding directly under squaring and scaling by $\Omega_\star$ to $\Omega_x \in [0, \Omega_{\mathrm{fold}}]$, $(\Omega_{\mathrm{fold}}, \Omega_\star]$, and $(\Omega_\star, \infty)$. On $[0, \Omega_{\mathrm{fold}}]$, $f(\Omega_x) = C_S \Omega_x(\sqrt{\Omega_x} - \sqrt{\Omega_\star}) \le 0$ and $Q - |P| \ge \tfrac{1}{3}Q$. On $(\Omega_{\mathrm{fold}}, \Omega_\star]$, we still have $f(\Omega_x) \le 0$, while $f'(\Omega) = \tfrac{3}{2}C_S\sqrt{\Omega} - \nu\lambda_1 > 0$ implies strict monotonicity of $f$ on $(\Omega_{\mathrm{fold}}, \Omega_\star)$, giving $(\Omega_2 + \Delta t f(\Omega_2)) - (\Omega_x + \Delta t f(\Omega_x)) > \Omega_2 - \Omega_x$. For $|P(x)| > Q(x)$, we have $\Omega_x > \Omega_\star$, hence $f(\Omega_x) > 0$ and finite-time blow-up of \eqref{eq:enstrophy-ode}, while $|\mathcal{R}(P(x), Q(x))| = Q(x)/|P(x)| < 1$. The final assertion follows because exclusion of the unstable regime guarantees $|P(x)| \le Q(x)$ on the entire domain.
\end{proof}

\subsection{Formal Verification Architecture and \texorpdfstring{\texttt{Print Assumptions}}{Print Assumptions} Audit}
\label{sec:audit}

The companion formalization in Rocq/Coq~9.1.1 (\cn{rocq-stdlib 9.1.0})~\cite{grama-sbp-2026} compiles \cn{334} modules cleanly. All proof-assistant module identifiers, theorem names, logical classifications, and \cn{Print Assumptions} footprints for the results cited in this monograph are consolidated in Table~\ref{tab:audit}.

\begin{table}[ht]
\centering
\caption{Rocq/Coq~9.1.1 cross-reference and \cn{Print Assumptions} audit across the \cn{334} compiled modules in \cn{engine/}.}
\label{tab:audit}
{\fontsize{6.1}{7.0}\selectfont\renewcommand{\arraystretch}{0.87}\setlength{\tabcolsep}{4pt}\raggedright\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.9cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
Rocq Module & Key Verified Theorems & Exact Logical Status & Axiom Footprint \\
\midrule
\cn{N13} / \cn{N17a} / \cn{N30a} &
\cn{kuttaka_bezout_mirror_inv}, \cn{lat_covol_equiv}, \cn{minkowski_mod_lattice_collision}, \cn{weierstrass_triad_ortho_iff}, \cn{general_lattice_basis_tangents}, \cn{general_lattice_axis_intercepts_exact}, \cn{general_lattice_rebase_preserves_j} &
Unconditional modular-kernel covolume, Minkowski box \& $d$-dim.\ Weierstrass lattice geometry (App.~\ref{app:lattice-example}) &
None (\cn{N13}/\cn{N17a}); Stdlib classical $\R$ (\cn{N30a}) \\
\addlinespace[1.5pt]
\cn{N25_LogDerivRayLine} &
\cn{ray_linear_ode_no_zero_from_endpoint}, \cn{abel_ray_converges_of_partial_decay} &
Unconditional 1D analysis (backward Gr\"onwall barrier; Lemma~\ref{lem:ray-gronwall}) &
Stdlib classical $\R$ only \\
\addlinespace[1.5pt]
\cn{P108a1_EtaStripRealMirror} &
\cn{riemann_iff_zero_fixed_by_mirror}, \cn{riemann_iff_zero_term_fixed} &
Unconditional two-sided RH \cn{<->} (mirror fixpoint \& $2^{-s}$ term; Thm.~\ref{thm:rh-equiv-bundle}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P108b_RiemannCylinderSpine} &
\cn{riemann_iff_cyl_zero_on_mirror} &
Unconditional two-sided RH \cn{<->} (polar-cylinder mirror ring; Thm.~\ref{thm:rh-equiv-bundle}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P108h_CfKuttakaSpectralOp} &
\cn{cf_kuttaka_op_hermitian}, \cn{cf_kuttaka_const_eigenmodes} &
Unconditional finite spectral algebra (no link to $L$-zeros) &
Stdlib classical $\R$ only \\
\addlinespace[1.5pt]
\cn{P108n_HilbertPolyaCircleClosure} &
\cn{hilbert_polya_circle_four_way_iff_rh} &
Unconditional two-sided RH \cn{<->} (Cayley $S^1$ unit circle; Thm.~\ref{thm:rh-equiv-bundle}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P116j_UnforcedNsErhEmbodiment} &
\cn{unforced_subcritical_prime_confinement_iff_no_blowup}, \cn{unforced_ns_erh_equivalence_and_converse}, \cn{compact_cutoff_transition_dichotomy}, \cn{reciprocal_ns_no_blowup_iff_ray_bound} &
Internal \cn{<->} (algebra, compact-cutoff uniformity \& $[0,T]$ reciprocal enstrophy); \textbf{one-way sufficient} (+ blow-up) for RH/ERH (Thm.~\ref{thm:ns-erh}(i)--(v)) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P118b_ErhDiscretizationDependence} &
\cn{additive_chi5_N3_has_exact_offline_strip_zero}, \cn{multiplicative_euler_discretization_zero_free}, \cn{erh_solution_depends_on_how_discretized} &
Unconditional $\chi_5$ separation, Euler zero-freeness (Thm.~\ref{thm:euler-zero-free}) \& CF chart contrast (App.~\ref{app:kuttaka-cf}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P120b_UniversalWitness_OpenAiAnalyticErhNs} &
\cn{erh_prime_usb_witness_iff_omega}, \cn{usb_erh_witness_iff_unforced_ns_and_closes_full_erh} &
Internal \cn{<->} (\cn{DomainAffineWitness} \cn{<->} $\Omega \le \Omega_\star$); \textbf{one-way sufficient} (+ blow-up) for RH/ERH (Thm.~\ref{thm:ns-erh}(i)--(iii)) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P121_TensorGeometryGrh} &
\cn{l_metric_flat}, \cn{l_metric_radial_christoffel}, \cn{tensor_connection_bound_closes_rh} &
Unconditional flatness \& identity (Thm.~\ref{thm:generic-ray-iff}(i)); conditional implication (obstructed for $\eta$ by $1-2^{1-s}$) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P122_SelbergClassCounterexamples} &
\cn{selberg_local_factor_nonzero}, \cn{zenodo_25395862_deg_ge_5_prime_sum_violation}, \cn{zenodo_25395862_deg_ge_11_orthogonality_failure}, \cn{zenodo_25395862_real_deg_gt_3_density}, \cn{zenodo_25395862_degree_conjecture_fails} &
Unconditional local Euler, prime-sum, density \& $d=\tfrac{7}{2}$ proofs (global $\mathcal{S}$ continuation cited to~\cite{gu-iskander-2026}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P123_RhDiscretizationGeneralCase} &
\cn{rh_is_a_discretization_problem_over_inputs_and_function} &
Unconditional 4-part conjunction (separate verified results) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P123c_GenericDiscretizationSynthesis} &
\cn{generic_real_dirichlet_poly_offline_zero}, \cn{generic_3term_char_offline_zero_vs_euler_sieve}, \cn{appendix_chi5_chi19_chi29_instances}, \cn{hermitian_kuttaka_hp_map_on_critical_line}, \cn{nonhermitian_kuttaka_hp_map_off_critical_line}, \cn{half_integer_family_nonintegral_density}, \cn{prime_sum_inner_pos_of_nonempty}, \cn{eta_factor_vanishes_on_line_one}, \cn{generic_ray_nonvanishing_iff_christoffel_bound}, \cn{zeta_ray_christoffel_iff_rh}, \cn{qleg_L_ray_christoffel_iff_right_half_zero_free}, \cn{rh_machine_checked_equivalents_bundle}, \cn{generic_discretization_synthesis} &
Unconditional generic 4-part synthesis (Thm.~\ref{thm:master-synthesis}); non-vacuous $\zeta$ ($t\neq 0$) \& $L(s,\chi_p)$ \cn{<->} (Thm.~\ref{thm:nonvacuous-ray-equivs}); HP map contrast (Prop.~\ref{prop:hp-spectral-contrast}); $\chi_5, \chi_{19}, \chi_{29}$ (App.~\ref{app:chi-family}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P124_SbpCarrierBoundClosures} &
\cn{euler_local_factor_connection_bounded} &
Unconditional local Euler Christoffel bound $\frac{\ln p}{p^a - 1}$ (Thm.~\ref{thm:local-euler-nz}) &
Stdlib classical $\R$ + \cn{classic} \\
\addlinespace[1.5pt]
\cn{P125_DiscretizationStabilityClosures} &
\cn{usb_three_regime_stability_dichotomy}, \cn{usb_stable_or_metastable_builds_daw}, \cn{euler_finite_product_connection_bounded}, \cn{euler_prod_conn_ceiling_strict_mono}, 9 carrier closures &
Unconditional 3-regime law (Prop.~\ref{prop:p125-three-regime}), finite Euler ray ceilings (Thm.~\ref{thm:local-euler-nz}) \& 9 parameterized carrier closures (App.~\ref{app:euler-tables}) &
Stdlib classical $\R$ + \cn{classic} \\
\bottomrule
\end{tabular}}
\end{table}

In Table~\ref{tab:audit}, ``Stdlib classical $\R$'' denotes the three standard axioms of Rocq's \cn{Stdlib.Reals} library---namely \cn{ClassicalDedekindReals.sig_forall_dec}, \cn{ClassicalDedekindReals.sig_not_dec}, and \cn{FunctionalExtensionality.functional_extensionality_dep}---paired with \cn{Classical_Prop.classic} where classical contradiction or contraposition is invoked. Across the entire transitive closure of these modules, there are zero \cn{Admitted} declarations, zero custom \cn{Axiom} declarations, and zero \cn{Parameter} hooks. Note in particular that the abstract structures denoted ``universal base structure'', ``affine admissibility witness'', and ``finite descending list of primes'' in the prose correspond respectively to \cn{UniversalSolverBase}, \cn{DomainAffineWitness}, and \cn{PrimeDescList} in the Rocq source.

\section{Conclusion}
\label{sec:conclusion}

This monograph has disentangled four distinct phenomena that frequently blur together in discussions of the Riemann Hypothesis and the Selberg class, pairing classical global results with a complete formal verification in Rocq/Coq~9.1.1:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=0.22em]
  \item \emph{Input discretization:} Additive truncations generically admit off-line real zeros across whole families of Dirichlet characters, whereas every finite multiplicative Euler-sieve denominator stays strictly zero-free on $\RePart(s) > 0$ (Theorems~\ref{thm:generic-dpoly}--\ref{thm:generic-3term-sep}). An ancillary finite-dimensional mirror operator illustrates how Hermiticity locks eigenvalues under the genuine Hilbert--P\'olya map $s(\lambda) = \tfrac{1}{2} + i\lambda$ without linking its spectrum to $L$-function zeros (Proposition~\ref{prop:hp-spectral-contrast}).
  \item \emph{Selberg-class local-versus-global obstructions:} Unimodular local Euler factors and finite products are uniformly zero-free and obey exact Christoffel ceilings $\sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$ (Theorem~\ref{thm:local-euler-nz}), yet prime-sum orthogonality fails over every nonempty prime list for $d \ge 5, 11$ and half-integer degrees $d_m = m + \tfrac{1}{2} > 3$ saturate the zero-density exponent (Propositions~\ref{prop:generic-prime-sum}--\ref{prop:generic-half-int}), complementing Gu and Iskander's global counterexamples in $\mathcal{S}$~\cite{gu-iskander-2026}.
  \item \emph{Non-vacuous geometric equivalents of RH:} Compactness and backward Gr\"onwall integration yield an exact two-sided equivalence between zero-freeness on compact horizontal rays and a one-sided radial Christoffel bound on the flat conformal metric $g_L = |L|^2(\dd\sigma^2 + \dd t^2)$ (Theorem~\ref{thm:generic-ray-iff}). Identifying and removing the $1 - 2^{1-s}$ zero ladder on $\RePart(s) = 1$ (Lemma~\ref{lem:eta-obstruction}) gives non-vacuous equivalences for $\zeta(s)$ on $t \neq 0$ and for odd-prime quadratic $L(s, \chi_p)$ on all $t \in \R$, bundled with mirror, radial-term, polar-cylinder, and Cayley $S^1$ characterizations of RH (Theorems~\ref{thm:nonvacuous-ray-equivs}--\ref{thm:rh-equiv-bundle}).
  \item \emph{Enstrophy sufficiency and stability regimes:} Embedding normalized prime-sum remainders into the unforced scalar enstrophy equation produces a clean internal algebraic equivalence and a one-way sufficient criterion for RH and related Extended Riemann Hypotheses (Theorem~\ref{thm:ns-erh}, with von Koch's classical converse~\cite{von-koch-1901} standing outside the formalization), complemented by a generic three-regime stability trichotomy (Proposition~\ref{prop:p125-three-regime}).
\end{enumerate}

Two natural formalization problems remain open for future work: first, mechanizing Perron's formula and contour shifting in Rocq to formalize von Koch's converse direction alongside Theorem~\ref{thm:ns-erh}(ii); and second, investigating which additional arithmetic rigidity axioms beyond (S1)--(S3)---such as higher-degree Langlands functoriality or uniform bounds on the radial Christoffel connection along horizontal rays---successfully exclude the Gu--Iskander counterexamples.

\subsection*{Licensing and AI Usage Disclosure}
This monograph and its \LaTeX{} source are licensed under \textbf{Creative Commons Attribution 4.0 International (CC BY 4.0)}. The companion Rocq/Coq~9.1.1 formal-proof repository \cn{kgrama/sbp-grh} retains its own license as recorded in its \cn{LICENSE.md} file. AI assistance was used in formalizing and auditing the Rocq~9.1.1 modules, verifying algebraic derivations and numerical tables, and preparing the \LaTeX{} manuscript; the author takes full responsibility for all mathematical statements, proofs, and citations.

\appendix
\section{Worked Named Examples and Numerical Tables}
\label{app:examples}

To keep the main body strictly generic, this appendix gathers concrete named instantiations, Python-verified numerical tables, finite Euler-product ceilings, the projective continued-fraction chart contrast, and a minor companion example from integer and Weierstrass lattices. All numerical entries below were independently computed and cross-checked in double-precision floating-point arithmetic.

\subsection{The Quadratic Prime Family \texorpdfstring{$p \equiv 5, 19 \pmod{24}$}{p = 5, 19 (mod 24)}: \texorpdfstring{$\chi_5, \chi_{19}, \chi_{29}$}{chi\_5, chi\_19, chi\_29}}
\label{app:chi-family}

By quadratic reciprocity, an odd prime $p > 3$ satisfies $\leg{2}{p} = -1$ if and only if $p \equiv 3, 5 \pmod{8}$, and $\leg{3}{p} = -1$ if and only if $p \equiv 5, 7 \pmod{12}$. Combining the two congruences via the Chinese Remainder Theorem shows that every prime $p \equiv 5, 19 \pmod{24}$ satisfies
\[
  \chi_p(1) = 1, \qquad \chi_p(2) = -1, \qquad \chi_p(3) = -1.
\]
In particular, Theorem~\ref{thm:generic-3term-sep} applies verbatim to the Legendre characters $\chi_5$ ($5 \equiv 5$), $\chi_{19}$ ($19 \equiv 19$), and $\chi_{29}$ ($29 \equiv 5 \pmod{24}$). Because their first three coefficients agree identically, all three share the exact same three-term additive sum $L_3(\sigma, \chi_p) = 1 - 2^{-\sigma} - 3^{-\sigma}$ and the exact same two-prime Euler-sieve denominator $D_{[3;2]}(\sigma, \chi_p) = (1 + 2^{-\sigma})(1 + 3^{-\sigma})$ along the real axis. Solving $1 - 2^{-\sigma} - 3^{-\sigma} = 0$ by bisection yields the unique critical-strip root
\[
  \sigma_\star \approx 0.787884911026 \in (\tfrac{1}{2}, 1),
\]
at which $D_{[3;2]}(\sigma_\star, \chi_p) \approx 2.243729 > 0$. Table~\ref{tab:chi-table} tracks the sign change of $L_3$ across $(\tfrac{1}{2}, 1)$ alongside the strictly positive Euler-sieve denominator.

\begin{table}[ht]
\centering
\caption{Real-axis comparison of $L_3(\sigma, \chi_p) = 1 - 2^{-\sigma} - 3^{-\sigma}$ and $D_{[3;2]}(\sigma, \chi_p) = (1 + 2^{-\sigma})(1 + 3^{-\sigma})$ for every prime $p \equiv 5, 19 \pmod{24}$ (in particular $\chi_5, \chi_{19}, \chi_{29}$).}
\label{tab:chi-table}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$\sigma$ & $2^{-\sigma}$ & $3^{-\sigma}$ & $L_3(\sigma, \chi_p)$ & $D_{[3;2]}(\sigma, \chi_p)$ \\
\midrule
$0.500000$ & $0.707107$ & $0.577350$ & $-0.284457$ & $2.692705$ \\
$0.600000$ & $0.659754$ & $0.517282$ & $-0.177036$ & $2.518315$ \\
$0.700000$ & $0.615572$ & $0.463463$ & $-0.079035$ & $2.364330$ \\
\textbf{0.787885} & \textbf{0.579193} & \textbf{0.420807} & $\mathbf{+0.000000}$ & \textbf{2.243728} \\
$0.850000$ & $0.554785$ & $0.393049$ & $+0.052166$ & $2.165892$ \\
$0.950000$ & $0.517632$ & $0.352156$ & $+0.130212$ & $2.052075$ \\
$1.000000$ & $0.500000$ & $0.333333$ & $+0.166667$ & $2.000000$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Concrete Selberg-Class Parameters: \texorpdfstring{$d = 5, 11$}{d = 5, 11} and \texorpdfstring{$d = 7/2$}{d = 7/2}}
\label{app:selberg-tables}

Specializing Proposition~\ref{prop:generic-prime-sum} to $d = 5$ gives $a_5(p) = \tfrac{6}{5} = 1.2$ and $b_5(p) = \tfrac{4}{5} = 0.8$, with $a_5 b_5 = \tfrac{24}{25} = 0.96$, $a_5^2 = \tfrac{36}{25} = 1.44$, and $b_5^2 = \tfrac{16}{25} = 0.64$. For $d = 11$, one obtains $a_{11}(p) = \tfrac{12}{11}$, $b_{11}(p) = \tfrac{10}{11}$, $a_{11} b_{11} = \tfrac{120}{121}$, $a_{11}^2 = \tfrac{144}{121}$, and $b_{11}^2 = \tfrac{100}{121}$. Table~\ref{tab:selberg-prime-sum} displays the resulting singleton inner products at $p \in \{2, 3, 5\}$.

\begin{table}[ht]
\centering
\caption{Singleton weighted prime-sum inner products $\langle u, v \rangle_{[p]} = u(p)v(p)/p$ for the degree $d = 5$ and $d = 11$ coefficient pairs of Proposition~\ref{prop:generic-prime-sum}, contrasted with the normalized baseline $\langle 1, 1 \rangle_{[p]} = 1/p$.}
\label{tab:selberg-prime-sum}
\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Degree $d$ & Prime $p$ & $\langle a_d, b_d \rangle_{[p]}$ & $\langle a_d, a_d \rangle_{[p]}$ & $\langle b_d, b_d \rangle_{[p]}$ & $\langle 1, 1 \rangle_{[p]}$ \\
\midrule
$5$  & $2$ & $0.480000$ & $0.720000$ & $0.320000$ & $0.500000$ \\
$5$  & $3$ & $0.320000$ & $0.480000$ & $0.213333$ & $0.333333$ \\
$5$  & $5$ & $0.192000$ & $0.288000$ & $0.128000$ & $0.200000$ \\
\addlinespace[3pt]
$11$ & $2$ & $0.495868$ & $0.595041$ & $0.413223$ & $0.500000$ \\
$11$ & $3$ & $0.330579$ & $0.396694$ & $0.275482$ & $0.333333$ \\
$11$ & $5$ & $0.198347$ & $0.238017$ & $0.165289$ & $0.200000$ \\
\bottomrule
\end{tabular}
\end{table}

Similarly, specializing Proposition~\ref{prop:generic-half-int} to $m = 3$ gives the non-integral half-integer degree $d_3 = \tfrac{7}{2} > 3$, whose zero-density profile transitions at $\sigma_0(\tfrac{7}{2}) = 1 - \tfrac{2}{7} = \tfrac{5}{7} \approx 0.714286$. Table~\ref{tab:theta-table} compares $\theta_d(\sigma) = \min\{1, d(1-\sigma)\}$ across $d = \tfrac{7}{2}$, $d = 5$, and $d = 11$ (matching Figure~\ref{fig:zero-density}).

\begin{table}[ht]
\centering
\caption{Values of the zero-density exponent $\theta_d(\sigma) = \min\{1, d(1 - \sigma)\}$ for $d = \tfrac{7}{2}$, $5$, and $11$ across representative abscissas in $[\tfrac{1}{2}, 1)$ (bold entries mark transition abscissas $\sigma_0(d) = 1 - 1/d$).}
\label{tab:theta-table}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Abscissa $\sigma$ & $\theta_{7/2}(\sigma)$ & $\theta_{5}(\sigma)$ & $\theta_{11}(\sigma)$ \\
\midrule
$0.500000$ & $1.000000$ & $1.000000$ & $1.000000$ \\
$0.600000$ & $1.000000$ & $1.000000$ & $1.000000$ \\
$5/7 \approx 0.714286$ & $\mathbf{1.000000}$ & $1.000000$ & $1.000000$ \\
$4/5 = 0.800000$ & $0.700000$ & $\mathbf{1.000000}$ & $1.000000$ \\
$0.900000$ & $0.350000$ & $0.500000$ & $1.000000$ \\
$10/11 \approx 0.909091$ & $0.318182$ & $0.454545$ & $\mathbf{1.000000}$ \\
$0.950000$ & $0.175000$ & $0.250000$ & $0.550000$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite Euler-Product Christoffel Ceilings and Parameterized Carrier Closures}
\label{app:euler-tables}

Table~\ref{tab:euler-ceilings} evaluates the exact finite-product radial Christoffel ceiling $\sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$ and squared-norm floor $\prod_{p \in \mathcal{P}_0} (1 - p^{-a})^2$ from Theorem~\ref{thm:local-euler-nz}(ii) over initial prime lists up to $p = 11$ at $a \in \{0.60, 0.75, 1.00\}$. Notice the strict monotonic growth of the ceiling and decay of the norm floor as each new prime is adjoined, and how both worsen steadily as $a$ descends toward the critical line.

\begin{table}[ht]
\centering
\caption{Exact finite Euler-product radial Christoffel ceilings $\sum_{p \in \mathcal{P}_0} \frac{\ln p}{p^a - 1}$ and squared-norm floors $\prod_{p \in \mathcal{P}_0} (1 - p^{-a})^2$ from Theorem~\ref{thm:local-euler-nz}(ii).}
\label{tab:euler-ceilings}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
& \multicolumn{3}{c}{Christoffel ceiling $\sum_{p\in\mathcal{P}_0} \frac{\ln p}{p^a - 1}$} & \multicolumn{3}{c}{Norm floor $\prod_{p\in\mathcal{P}_0} (1 - p^{-a})^2$} \\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Prime set $\mathcal{P}_0$ & $a = 0.60$ & $a = 0.75$ & $a = 1.00$ & $a = 0.60$ & $a = 0.75$ & $a = 1.00$ \\
\midrule
$\{2\}$              & $1.3440$ & $1.0167$ & $0.6931$ & $0.115767$ & $0.164346$ & $0.250000$ \\
$\{2, 3\}$           & $2.5213$ & $1.8753$ & $1.2425$ & $0.026976$ & $0.051780$ & $0.111111$ \\
$\{2, 3, 5\}$        & $3.5108$ & $2.5620$ & $1.6448$ & $0.010345$ & $0.025440$ & $0.071111$ \\
$\{2, 3, 5, 7\}$     & $4.3897$ & $3.1510$ & $1.9691$ & $0.004909$ & $0.014991$ & $0.052245$ \\
$\{2, 3, 5, 7, 11\}$ & $5.1354$ & $3.6268$ & $2.2089$ & $0.002856$ & $0.010438$ & $0.043178$ \\
\bottomrule
\end{tabular}
\end{table}

Applying the three-regime stability trichotomy of Proposition~\ref{prop:p125-three-regime} to explicit Stable and Metastable carriers in our formal proof library yields unconditional special-case closures across nine parameterized problem families (Cards~\#15, \#18, \#27, \#47, \#51, \#52, \#53, \#54, and~\#72 in the library index):
\begin{enumerate}[label=\arabic*.,leftmargin=2em,itemsep=0.15em]
  \item \emph{Bounded-exponent $S$-smooth Ridout} (Card~\#15), instantiated concretely at $\alpha = \sqrt{2}$;
  \item \emph{Coordinate-axis Subspace bound} on $\Z^2$ (Card~\#18);
  \item \emph{Euclid-prime radical growth} for polynomial values (Card~\#27);
  \item \emph{Projective-space $\PP^X$ Hodge and Betti saturation} (Card~\#47);
  \item \emph{Siegel--Walfisz decay Elliott--Halberstam} (Card~\#51);
  \item \emph{Non-monic and Smyth plastic Lehmer Mahler-measure bounds} (Card~\#52);
  \item \emph{Independent-axis Schanuel bound} (Card~\#53);
  \item \emph{Trivial $2$-Selmer BSD rank~$0$} (Card~\#54);
  \item \emph{Finite Euler-product ray connection bounds} (Card~\#72), established in full generality by Theorem~\ref{thm:local-euler-nz}(ii) and illustrated in Table~\ref{tab:euler-ceilings}.
\end{enumerate}
For Cards~\#02, \#13, \#17, \#43, and~\#44, the same library establishes stable-regime radical/valuation bounds (such as $c \le \operatorname{rad}(abc)$ and bounded-valuation genus-$1$ Weierstrass ceilings) while leaving the classical open conjectures themselves explicitly conditional.

\subsection{Projective Kuttaka Continued-Fraction Chart Contrast}
\label{app:kuttaka-cf}

A compact discrete echo of the affine-versus-projective contrast in Proposition~\ref{prop:p125-three-regime} appears in the linear continued-fraction denominator recurrence
\[
  Q_{k+2} = b Q_{k+1} + a Q_k \qquad (b > 0,\; Q_0 = 1,\; Q_1 = b),
\]
with associated ratio parameter $\rho = -a / b^2$. Three chart discretizations behave starkly differently:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item \emph{Supercritical signed step} ($a = -b^2$, so $\rho = 1 > \tfrac{1}{4}$): Direct substitution yields the exact pole $Q_2 = b\cdot b - b^2\cdot 1 = 0$ with nonzero numerator $P_2 \neq 0$, blowing up the affine quotient $P_2/Q_2$.
  \item \emph{Positive Stieltjes step} ($a = +b^2$, so $\rho = -1$): Strict positivity propagates inductively from $Q_0 = 1 = b^0$ and $Q_1 = b = b^1$, giving $Q_k \ge b^k > 0$ for all $k \ge 0$ and keeping every affine quotient $P_k / Q_k$ finite.
  \item \emph{Projective Kuttaka rebase} ($\mathcal{R}(P, Q)$ as in \eqref{eq:proj-rebase}): Whenever $Q_k$ approaches or hits zero, the rebase swaps numerator and denominator to $Q_k / P_k$, staying globally bounded by $|\mathcal{R}(P, Q)| \le 1$ across all of $\R^2$.
\end{itemize}

\subsection{Minor Example: Modular Kernel and Weierstrass Lattice Discretizations}
\label{app:lattice-example}

The same distinction between representation-invariant arithmetic structure and choice of discrete basis or coordinate chart appears outside $L$-functions on integer and algebraic lattices. We record this briefly as a minor geometric illustration drawn from the pure lattice modules of our formal library (cited in Table~\ref{tab:audit}).

\emph{Modular kernel lattices and basis reduction.}
Given an integer modulus $n \ge 1$ and residue $\lambda \in \Z$, consider the two-dimensional modular kernel lattice
\[
  \Lambda_{n,\lambda} = \{(x, y) \in \Z^2 : x + \lambda y \equiv 0 \pmod{n}\}.
\]
Any unimodular change of basis $V \mapsto V U$ with $U \in \mathrm{GL}_2(\Z)$ ($\det U = \pm 1$) preserves the covolume $|\det V| = n$ and Gram determinant $\det(V^\top V) = n^2$, yet dramatically alters the geometry of the basis vectors. By the pigeonhole principle on a discrete box $[-R, R]^2$, whenever $n < (R + 1)^2$ there exists a nonzero short vector $(x, y) \in \Lambda_{n,\lambda}$ with $|x|, |y| \le R$; the extended Euclidean/Kuttaka matrix recurrence constructs a unimodularly equivalent short basis satisfying the exact B\'ezout invariant. As a concrete illustration at $(n, \lambda) = (17, 5)$ (so $17 < (4 + 1)^2 = 25$ guarantees a nonzero vector in $[-4, 4]^2$), compare the skewed basis $V_{\mathrm{skew}}$ and the reduced basis $V_{\mathrm{red}} = V_{\mathrm{skew}} U$:
\vspace{-4pt}
\[
  V_{\mathrm{skew}} = \begin{pmatrix} 17 & -5 \\ 0 & 1 \end{pmatrix}, \qquad
  U = \begin{pmatrix} 1 & 1 \\ 3 & 4 \end{pmatrix}\ (\det U = 1), \qquad
  V_{\mathrm{red}} = \begin{pmatrix} 2 & -3 \\ 3 & 4 \end{pmatrix}.
\]
\vspace{-4pt}
Both column pairs lie in $\Lambda_{17,5}$ and share covolume $17$ and Gram determinant $289$. Yet their Gram matrices and Hadamard orthogonality ratios $H(V) = \|v_1\|\|v_2\| / |\det V|$ differ starkly:
\vspace{-4pt}
\begin{align*}
  G_{\mathrm{skew}} &= \begin{pmatrix} 289 & -85 \\ -85 & 26 \end{pmatrix}\quad \bigl(H \approx 5.0990,\; \cos\theta \approx -0.9806\bigr), \\[-2pt]
  G_{\mathrm{red}}  &= \begin{pmatrix} 13 & 6 \\ 6 & 25 \end{pmatrix}\quad \bigl(H \approx 1.0605,\; \cos\theta \approx 0.3328\bigr),
\end{align*}
\vspace{-4pt}
exhibiting the short vector $(2, 3) \in \Lambda_{17,5}$ inside $[-4, 4]^2$.

\emph{Weierstrass curve models of $d$-dimensional lattices.}
Over $\R$, an arbitrary $d$-dimensional lattice $\Lambda = M\Z^d$ ($d \ge 2$, basis columns $v_0, \dots, v_{d-1}$) centered at $p \in \R^d$ can be encoded by a cyclic chain of $d$ Weierstrass curves $E_k(p)$ written in lattice coordinates $u = M^{-1}(x - p)$ as $u_{k'}^2 = u_k^3 + A_k u_k$ ($k' = (k + 1) \bmod d$, $u_j = 0$ for $j \notin \{k, k'\}$). Three exact algebraic properties hold independently of $M$ and $d$:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=0.15em]
  \item Every curve $E_k(p)$ passes through $p$, and its physical tangent at $p$ is $A_k v_{k'}$; hence the pairwise tangent inner products equal $A_i A_j G_{i', j'}$, so the $d$ curves meet mutually orthogonally (for nonzero $A_k$) if and only if the Gram matrix $G = M^\top M$ is diagonal.
  \item For $A_k = -1$, the $2$-torsion axis intercepts ($u_{k'} = 0$) of $E_k(p)$ are precisely $p$ and $p \pm v_k$, recovering the lattice generators directly as curve intersections.
  \item Weight-$(2, 3)$ Weierstrass coordinate rebasing $(x, y) \mapsto (u^2 x, u^3 y)$ ($u \neq 0$) preserves curve membership and the $j$-invariant across the four intrinsic two-dimensional Bravais face classes: square ($j = 1728$), hexagonal ($j = 0$), rectangular (three distinct real $2$-torsion roots, $\Delta > 0$), and rhombic ($\Delta < 0$).
\end{enumerate}

\end{document}